\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\A}{\mathcal{A}}
\newcommand{\W}{\mathcal{W}}
\newcommand{\Gsp}{\mathcal{G}}
\newcommand{\BB}{\mathrm{BB}}
\newcommand{\FP}{\mathrm{FP}}
\newcommand{\FL}{\mathrm{FL}}
\newcommand{\FH}{\mathrm{FH}}
\newcommand{\cd}{\operatorname{cd}}
\newcommand{\gd}{\operatorname{gd}}
\newcommand{\tcd}{\operatorname{tcd}}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}

\begin{document}
\raggedbottom

\title[Geometric dimension, marked groups, and Artin kernels]{Geometric dimension, marked groups, and character kernels in right-angled Artin groups}
\author{Fereydoun Memarzanjany}
\date{January 2, 2027}

\begin{abstract}
For Brown--Leary groups with fixed admissible
outer embeddings and infinitely many exponents, the parameter map
embeds a Cantor set into marked-group space.
Every comeagre parameter set yields $2^{\aleph_0}$ quasi-isometry classes.
Suppose inclusions of connected subcomplexes of aspherical two-complexes
induce locally indicable kernels on fundamental groups.
For finitely presented $F$ with $F/N$ virtually of geometric dimension
at most two, Adams's subgroup of $N$ lies in the normal closure in $F$
of finitely many elements of $N$.
For infinite parameter sets, all finite-index subgroups of Brown--Leary groups
with leaves of geometric dimension two have cohomological dimension two
and geometric dimension three. This conditionally answers Brown's question negatively.
The kernel assumption also gives this gap for Leary groups with infinite
parameter sets on finite acyclic aspherical flag complexes of dimension two
with nontrivial fundamental group.
Unconditionally, we give dimension formulas for integral character kernels
of finitely generated right-angled Artin groups.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

For a discrete group $G$, the cellular chain complex of the universal cover of
any classifying space $K(G,1)$ provides a free resolution of the trivial
$\Z G$-module $\Z$, so the integral cohomological dimension $\cd G$ never
exceeds the geometric dimension $\gd G$. Eilenberg and Ganea~\cite{EilenbergGanea1957}
proved in 1957 that $\gd G = \cd G$ whenever $\cd G \ge 3$ and that
$\gd G \le 3$ whenever $\cd G = 2$. In dimension one, Stallings~\cite{Stallings1968}
and Swan~\cite{Swan1969} showed that every group with $\cd G \le 1$ is free
and hence satisfies $\gd G = \cd G$. What remained was the dimension-two
Eilenberg--Ganea problem: whether $\cd G = 2$ always forces $\gd G = 2$.

Bestvina and Brady~\cite[Main Theorem and Section~8]{BestvinaBrady1997} used
discrete Morse theory on universal covers of Salvetti complexes of
right-angled Artin groups $A_L$ to separate homological finiteness properties
from finite presentability, showing in particular~\cite[Theorem~8.7]{BestvinaBrady1997}
that for a flag triangulation $L$ of a spine of the Poincar\'e homology
sphere, at least one of the Eilenberg--Ganea conjecture and Whitehead's 1941
asphericity conjecture~\cite{Whitehead1941} must fail; see also
Howie~\cite{Howie1999} and Leary--Petrosyan~\cite[Section~5.6]{LearyPetrosyan2026}.
Leary~\cite{Leary2018} extended the Bestvina--Brady construction by branched
cubical coverings to obtain uncountably many groups $G_L(S)$ ($S \subseteq \Z$)
of type $\FP$, and Kropholler, Leary, and
Soroko~\cite[Theorem~1.1]{KrophollerLearySoroko2020} proved that when $L$ is
not simply connected these groups represent $2^{\aleph_0}$ quasi-isometry
classes. Bypassing cubical Morse theory altogether, Brown and
Leary~\cite{BrownLeary2025} subsequently constructed uncountable families
$G(S)$ ($S \subseteq D \subseteq \Z \setminus \{0\}$) of groups of type $\FP$
via graphical small cancellation theory over a finite acyclic polygonal
two-complex $K$.

Two questions left open in~\cite{BrownThesis,BrownLeary2025} motivate the
first half of this paper. Brown's thesis~\cite[Chapter~3, Theorems~4.19 and~4.20]{BrownThesis}
established uncountably many quasi-isometry classes for very-suitable complexes,
sufficiently large bases $k$ depending on the complex, exponents $k^i$ and
specific ascending HNN outer groups. Brown and Leary~\cite[Section~8,
pp.~32--33]{BrownLeary2025} left this open for arbitrary infinite recursively
enumerable $D \subseteq \Z \setminus \{0\}$ and allowed embeddings into groups
of type $\mathrm{F}$. They
suggested proving continuity of the parameter map $S \mapsto G(S)$ into
Grigorchuk's space of marked groups~\cite{Grigorchuk1984} in order to apply
the Baire-category criterion of Minasyan, Osin, and
Witzel~\cite[Corollary~1.2]{MinasyanOsinWitzel2021}. Second, in~\cite[Chapter~3,
Open Question~3.33]{BrownThesis} (see also~\cite[Section~8, p.~32]{BrownLeary2025}),
Brown asked whether $\gd G(S) = 2$ holds for all parameters $S$ in his ascending HNN family.

Meanwhile, recent manuscripts addressed the dimension-two problem. In
September 2026, an OpenAI research manuscript~\cite[Theorem~1.1 and Proposition~4.5]{OpenAIEG2026}
gave a proof, via localized $\mathrm{SU}(2)$ Gerstenhaber--Rothaus
degree theory, that the Bestvina--Brady group $\BB_L$ on a specific finite
acyclic flag triangulation $L$ of the presentation two-complex of
$\langle x,y \mid x^2 = y^5,\; x^2 = (xy^{-1})^3 \rangle$ is finitely
generated, residually finite, and of type $\FL$ with $\cd \BB_L = 2$ and
$\gd \BB_L = 3$. On 14 December 2026, Bartholdi, Ionin, Kuzminskiy, and
Mikhailov~\cite{BIKM2026} posted a proposed proof of Whitehead's asphericity conjecture
in strengthened form: every connected subcomplex of a contractible
two-complex is aspherical with locally indicable fundamental
group~\cite[Corollary~B, p.~1]{BIKM2026}, and for every connected subcomplex
$X_0$ of a connected aspherical two-complex $X$, $X_0$ is aspherical and
$\ker(\pi_1(X_0) \to \pi_1(X))$ is locally
indicable~\cite[Corollary~C, p.~1]{BIKM2026}. On 28 December 2026,
Grenfell~\cite[Theorems~A and~B]{Grenfell2026} reports embedding OpenAI's group into two-generator
perfect linear groups of $\cd = 2$ and $\gd = 3$ and obtaining quartic
homological Dehn lower bounds. Grenfell also notes~\cite[Proposition~3]{Grenfell2026}
that for \emph{finitely presented} groups of $\cd = 2$ the asphericity
conclusion of~\cite[Corollary~C]{BIKM2026} reduces $\gd = 2$ to achieving
Hillman's deficiency bound $b_1 - b_2$.

In this paper we prove four main results, carefully separating unconditional
theorems from deductions conditional on recent preprints. First, we establish
continuity of $S \mapsto G(S)$ into marked groups unconditionally in full
generality (Theorem~\ref{thm:marked-continuity}). Second, conditional on the
kernel assertion of~\cite[Corollary~C]{BIKM2026}, we prove a general
normal-closure obstruction for presentation kernels $N = \ker(F \twoheadrightarrow G)$
using Adams's subgroup $\A(N)$ whenever $G$ virtually has geometric dimension
at most two, and deduce virtual $\cd = 2$ and $\gd = 3$ across all
infinite-parameter Brown--Leary groups with two-dimensional leaves, answering
Brown's Open Question~3.33 negatively (Theorem~\ref{thm:kernel-and-bl-gap} and
Proposition~\ref{prop:brown-question}). Third, we apply both the algebraic
obstruction and cubical slab retractions to Leary's groups $G_L(S)$,
Bestvina--Brady groups $\BB_L$, and the class $\W$ of CW subcomplexes of
contractible two-complexes (Section~\ref{sec:leary}). Fourth, without any
preprint assumption, we compute $\cd(\ker\chi)$ and $\gd(\ker\chi)$ for every
integral character $\chi : A_L \to \Z$ of a right-angled Artin group in terms
of ordinary Bestvina--Brady subgroups (Theorem~\ref{thm:artin-weights-intro}),
and separate two algorithmic undecidability inputs in
Section~\ref{sec:weights}.

\begin{definition}\label{def:dimensions-and-spaces}
Let $G$ be a discrete group and $R$ a nonzero commutative ring with identity.
\begin{enumerate}
\item The \emph{cohomological dimension} $\cd_R G \in \N \cup \{\infty\}$ is
the least length of a projective resolution of the trivial left $RG$-module
$R$ (with $\N = \{0,1,2,\dots\}$); we write $\cd G := \cd_\Z G$. The
\emph{geometric dimension} $\gd G \in \N \cup \{\infty\}$ is the least
dimension of a connected aspherical CW complex $X$ (allowing arbitrarily many
cells) with $\pi_1(X) \cong G$, so $\gd\{1\} = 0$.
\item For $n \in \N$, $G$ is of \emph{type $\FP_n(R)$} if $R$ admits a
projective $RG$-resolution finitely generated in degrees $\le n$. A group is
of \emph{type $\FP$} (respectively, \emph{type $\FL$}) over $\Z$ if $\Z$
admits a finite-length resolution by finitely generated projective
(respectively, finitely generated free) $\Z G$-modules; of \emph{type $\FH$}
if there exists a free cocompact integrally acyclic $G$-CW
complex; and of \emph{type $\mathrm{F}$} if $G$ admits a finite CW
classifying space $K(G,1)$. Here \emph{acyclic} always means vanishing reduced
integral homology $\widetilde{H}_*(-;\Z) = 0$ unless another ring is named.
\item A group $Q$ is \emph{locally indicable} if every nontrivial finitely
generated subgroup of $Q$ admits a surjective homomorphism onto $\Z$ (so
$\{1\}$ is locally indicable). For any group $N$, \emph{Adams's subgroup}
$\A(N)$~\cite{Adams1955} (see also~\cite[Section~2.4, Definition~2.9]{Ivanov2026})
is the intersection of $\ker\varphi$ over all homomorphisms $\varphi : N \to Q$
into locally indicable groups $Q$.
\item For $m \ge 1$, the space $\Gsp_m$ of \emph{$m$-marked groups} consists
of equivalence classes of pairs $(G,\underline{y})$ where
$\underline{y} = (y_1,\dots,y_m)$ generates $G$, identified with normal
subgroups $\ker(F_m \twoheadrightarrow G)$ of the free group $F_m$ carrying
the compact Hausdorff second-countable topology induced from $\{0,1\}^{F_m}$.
Identifying $(G,(y_1,\dots,y_m))$ with $(G,(y_1,\dots,y_m,1))$ embeds $\Gsp_m$
as a clopen subspace of $\Gsp_{m+1}$, and the topological union
$\Gsp = \bigcup_{m \ge 1} \Gsp_m$ is the \emph{space of marked finitely
generated groups}~\cite{Grigorchuk1984,MinasyanOsinWitzel2021}.
\end{enumerate}
\end{definition}

Our first main theorem requires no preprint assumption. Section~\ref{sec:marked}
recalls Brown and Leary's spectacular complexes $K$, central groups $H(S)$,
polygon boundary subgroups $B_P$, outer groups $E_P$ of type $\mathrm{F}$, and
star amalgams $G(S)$.

\begin{theorem}\label{thm:marked-continuity}
Fix a spectacular two-complex $K$, an infinite subset
$D \subseteq \Z \setminus \{0\}$, and for each polygon $P$ of $K$ an embedding
$B_P \hookrightarrow E_P$ into a group $E_P$ of type $\mathrm{F}$, as
in~\cite[Definition~1.1 and Proposition~1.3]{BrownLeary2025}. Fix any finite
generating tuple $\underline{y} = (y_1,\dots,y_m)$ of $G(\varnothing)$ and
mark each $G(S)$ ($S \subseteq D$) by the image $\bar{\underline{y}}_S$ of
$\underline{y}$ under the natural epimorphism $G(\varnothing) \twoheadrightarrow G(S)$.
Then the map
\[
  \Phi : \{0,1\}^D \longrightarrow \Gsp_m \subseteq \Gsp,
  \qquad S \longmapsto (G(S),\bar{\underline{y}}_S),
\]
is a homeomorphism of the Cantor space $\{0,1\}^D$ onto a nonempty closed
perfect subset of $\Gsp$. Consequently, every comeagre subset of $\{0,1\}^D$
yields $2^{\aleph_0}$ quasi-isometry classes of groups of type $\FP$.
\end{theorem}

Theorem~\ref{thm:marked-continuity} supplies the continuity step proposed by
Brown and Leary~\cite[Section~8, pp.~32--33]{BrownLeary2025}. The key
difficulty is that membership of a central word in an amalgamated polygon
subgroup $B_P \le H(S)$ cannot be tested naively without controlling
arbitrarily high powers in $B_P$; Lemma~\ref{lem:bp-membership} resolves this
by projecting first to the terminal quotient $H(D)$ to isolate at most one
candidate element of $B_P$, reducing membership to a single word-triviality
test in $H(S)$ without distortion bounds or decision algorithms. We note that
\href{https://thomasmbrown.github.io/maths.html}{T.~M.~Brown's research webpage} lists manuscripts in progress on uncountably
many quasi-isometry classes of groups of type $\FP$ and on spectacular
complexes; we make no claim of priority over unpublished work of those
authors.

Our second main theorem isolates the algebraic mechanism behind virtual
dimension gaps under the local-indicability kernel conclusion
of~\cite[Corollary~C]{BIKM2026}: for every connected CW complex $X$ of
dimension at most two that is aspherical and every connected CW subcomplex
$X_0 \subseteq X$, the kernel of $\pi_1(X_0,x_0) \to \pi_1(X,x_0)$ is locally
indicable. For a subset $T$ of a group $F$, we write $\ncl{T}_F$ for the
normal closure of $T$ in $F$.

\begin{theorem}\label{thm:kernel-and-bl-gap}
Assume the kernel assertion of~\cite[Corollary~C]{BIKM2026}.
\begin{enumerate}
\item Let $p : F \twoheadrightarrow G$ be a surjective homomorphism from a
finitely presented group $F$ onto a group $G$ with kernel $N = \ker p$. If $G$
has a finite-index subgroup $U \le G$ satisfying $\gd U \le 2$, then there
exists a finite subset $T \subseteq N$ such that
\begin{equation}\label{eq:adams-containment}
  \A(N) \subseteq \ncl{T}_F \subseteq N.
\end{equation}
In particular, if $N$ is normally generated in $F$ by a family of finitely
generated subgroups of $N$ each having finite abelianization, then $G$ is
finitely presented.
\item Let $K$, $D$, and $B_P \hookrightarrow E_P$ be as in
Theorem~\ref{thm:marked-continuity}. If $S \subseteq D$ is infinite, then no
finite-index subgroup of $G(S)$ has geometric dimension at most two. If in
addition $\gd E_P = 2$ for every polygon $P$ of $K$, then every finite-index
subgroup $U \le G(S)$ satisfies
\begin{equation}\label{eq:bl-virtual-dim}
  \cd U = 2, \qquad \gd U = 3.
\end{equation}
In this case there exists a comeagre subset of $\{0,1\}^D$ spanning
$2^{\aleph_0}$ quasi-isometry classes of groups of type $\FP$, none embeddable
in any finitely presented group, such that every finite-index subgroup of
every member satisfies~\eqref{eq:bl-virtual-dim}.
\end{enumerate}
\end{theorem}

In Proposition~\ref{prop:brown-question} we verify that subdividing Brown and
Leary's heptagonal pre-suitable complex $K_2$~\cite[Section~7]{BrownLeary2025}
by any integer factor $d \ge 11$ and taking their ascending HNN leaf groups
for powers $k^i$ ($k \ge 2$) simultaneously satisfies both the journal's
spectacularity axioms~\cite[Definition~1.1]{BrownLeary2025} and the
very-suitability axioms of Brown's thesis~\cite[Chapter~2, Definition~1.8, and
Chapter~3, Section~1.4]{BrownThesis}, thereby giving, under the kernel assertion, a negative answer to
Brown's Open Question~3.33~\cite[Chapter~3]{BrownThesis} on the common domain
of both texts. We use local indicability of the kernel in~\cite[Corollary~C]{BIKM2026}.
For the finite acyclic complexes in these examples, asphericity alone allows
a nontrivial fundamental group. Such a group is finitely generated and
perfect, so it equals its own Adams subgroup.

In Section~\ref{sec:leary} we prove the analogous virtual obstruction for
Leary's groups $G_L(S)$ whenever $S \subseteq \Z$ is infinite and $\pi_1(L)$
fails local indicability (Proposition~\ref{prop:leary-obstruction}), deduce
that for any finite integrally acyclic flag complex $L$ of dimension two every
finite-index subgroup of $\BB_L$ has $\gd = 2$ if and only if $L$ is
contractible and $\gd = 3$ otherwise under~\cite[Corollary~C]{BIKM2026}
(Corollary~\ref{cor:bb-and-leary}), and establish both directions of the
topological comparison with the class $\W$ of CW subcomplexes of possibly
infinite contractible two-complexes (Theorem~\ref{thm:w-transfer} and
Corollary~\ref{cor:h2-zero-flag}). Unlike OpenAI's unconditional
$\mathrm{SU}(2)$ argument~\cite{OpenAIEG2026}, Corollary~\ref{cor:bb-and-leary}
remains conditional on~\cite{BIKM2026} but covers complexes $L$ whose
fundamental group has no nontrivial finite
quotients, such as Higman's four-generator group~\cite{Higman1951}.

Our final main theorem treats arbitrary integral characters of right-angled
Artin groups and requires no preprint assumption. For a finite flag simplicial
complex $L$, let $A_L$ be the right-angled Artin group generated by the vertex
set $L^0$ with commutation relations $[u,v] = 1$ across edges $\{u,v\}$ of
$L^1$ (with $A_\varnothing = \{1\}$), and write $\BB_L = \ker\chi_1$ for the
kernel of the standard height homomorphism $\chi_1 : A_L \to \Z$ sending every
vertex to $1$ (with $\BB_\varnothing = \{1\}$). Compare Barquinero, Ruffoni,
and Ye~\cite[Theorems~1.1 and~3.2]{BarquineroRuffoniYe2021} for graph-of-groups splittings of
discrete Artin kernels.

\begin{theorem}\label{thm:artin-weights-intro}
Let $L$ be any finite flag simplicial complex, let $\chi : A_L \to \Z$ be any
group homomorphism (possibly zero), and set $U = \ker\chi$. Let $M$ be the
full subcomplex of $L$ spanned by $\{v \in L^0 : \chi(v) \ne 0\}$. For each
simplex $\sigma$ of $L$ contained in $L^0 \setminus M^0$ (including the empty
simplex $\sigma = \varnothing$ of cardinality $|\sigma| = 0$), let $M_\sigma$
be the full subcomplex of $M$ spanned by vertices adjacent in $L$ to every
vertex of $\sigma$, so that $M_\varnothing = M$. Then
\begin{equation}\label{eq:weighted-dimensions}
  \cd U = \max_{\sigma} \bigl(|\sigma| + \cd \BB_{M_\sigma}\bigr),
  \qquad
  \gd U = \max\{\cd U,\, \gd \BB_M\},
\end{equation}
where $\sigma$ ranges over all cliques (simplices) of zero-weight vertices in
$L$, including $\sigma = \varnothing$. Moreover, $\cd U$ is effectively
computable from $(L,\chi)$.
\end{theorem}

In Section~\ref{sec:weights} we prove Theorem~\ref{thm:artin-weights-intro}
and deduce two distinct algorithmic consequences. Combining
Corollary~\ref{cor:bb-and-leary} with the two-generator, two-relator
Adian--Rabin theorem of MacManus and Vankov~\cite[Theorem~B]{MacManusVankov2026}
shows that $\gd \BB_L = 2$ is undecidable from a finite acyclic flag
two-complex $L$ of dimension two even with a uniform word-problem algorithm on
the edge generators (Corollary~\ref{cor:undecidable-flag}(1)), while
\cite[Theorem~B]{MacManusVankov2026} \emph{alone}---without~\cite{BIKM2026}---shows
that it is undecidable from a finite presentation of $F$ whether its maximal
locally indicable quotient $F/\A(F)$ is finitely presented, even when
$F/\A(F)$ is promised to have type $\FH$, type $\FL$, and $\cd = 2$
(Corollary~\ref{cor:undecidable-flag}(2)). Conversely,
\cite[Corollary~C]{BIKM2026} \emph{alone}---without~\cite{MacManusVankov2026}---yields
a uniform computable sequence of recursive presentations of groups of type
$\FH$ and $\cd = 2$ whose geometric dimension encodes the halting problem
(Proposition~\ref{prop:recursive-gd}).

Because the kernel of an epimorphism between finitely presented groups is
already finitely normally generated, Theorem~\ref{thm:kernel-and-bl-gap}(1) is
automatic for finitely presented targets, and the slab retraction in
Theorem~\ref{thm:w-transfer}(2) likewise requires an infinite parameter set
$S$. Thus the geometric dimension of $G(S)$ for finite nonempty $S$, of
$G_L(S)$ for finite $S$ with $|S| \ge 2$, and the existence of a finitely
presented group with $\cd = 2$ and $\gd = 3$ all remain open here. Nothing in
this paper decides group coherence, the Andrews--Curtis conjecture, or the
slice--ribbon problem.

\section{Methodology}\label{sec:methods}

The proofs in Sections~\ref{sec:marked}--\ref{sec:weights} are mathematical
arguments on paper. We state explicitly where we assume results
from~\cite{BIKM2026,MacManusVankov2026}. The note on twisted second homology
is separate. No result here requires its local-system criterion.

The project records attribute research direction and selection of the
problems to Fereydoun Memarzanjany. The following account identifies the
documented use of AI tools in the research and writing.
\begin{enumerate}
\item \emph{Initial cubical and subcomplex deductions.} Anthropic Claude
Opus~5.6 developed early versions of the Leary slab homotopy-domination argument
(Theorem~\ref{thm:w-transfer}(2)), the Bestvina--Brady and Leary acyclic
dimension consequences (Corollary~\ref{cor:bb-and-leary}), the finite-ambient
relative flag transfer and $H^2(L;\Z) = 0$ corollary
(Theorem~\ref{thm:w-transfer}(1) in the finite case and
Corollary~\ref{cor:h2-zero-flag}), and the two undecidability reductions for
geometric dimension (Corollary~\ref{cor:undecidable-flag}(1) and
Proposition~\ref{prop:recursive-gd}).
\item \emph{Marked-group continuity, Adams-subgroup kernel obstruction, and
weighted Artin kernels.} OpenAI GPT-6.3 Astra and OpenAI Codex (running
GPT-6.3 Astra Ultra) contributed to the terminal-projection proof of marked-group
continuity for arbitrary allowed outer embeddings in Brown--Leary families
(Theorem~\ref{thm:marked-continuity} and
Lemmas~\ref{lem:word-locality}--\ref{lem:bp-membership}), formulated and proved
the general Adams-subgroup presentation-kernel theorem and its application to
Brown--Leary groups and Brown's Open Question~3.33
(Theorem~\ref{thm:kernel-and-bl-gap}, Theorem~\ref{thm:finite-closure}, and
Proposition~\ref{prop:leary-obstruction}), constructed the locally free
perfect ascending HNN counterexample separating $H_1(N;\Q) = 0$ from
$\A(N) = N$ (Remark~\ref{rem:hnn-locally-free}), extended the positive
$\W$-transfer to infinite ambient contractible two-complexes
(Theorem~\ref{thm:w-transfer}(1)), proved the unconditional dimension formulas
for arbitrary integral characters of right-angled Artin groups
(Theorem~\ref{thm:artin-weights-intro}) and the maximal locally indicable
quotient undecidability statement (Corollary~\ref{cor:undecidable-flag}(2)),
and supplied earlier Python checks.
\item \emph{Consolidation and drafting.} Google Gemini~4 Carbon prepared the
consolidated manuscript, literature checks and computational controls from the
earlier work. Contributions included the subdivision comparison in
Proposition~\ref{prop:brown-question}, the finite-exponent argument in
Lemma~\ref{lem:adams-union} and the connected-component argument in
Theorem~\ref{thm:w-transfer}(2).
\item \emph{Review and revision.} OpenAI Codex (GPT-6.3 Astra, Max) reviewed
the preceding draft, checked mathematical arguments and references, and
revised the hypotheses, proofs, attribution and finite checks, including
the Higman example and the permutation tests.
\end{enumerate}

There is no Lean formalization of this paper. The Lean statements associated
with~\cite{BIKM2026} allow infinite ambient CW complexes. The OpenAI
formalization accompanying~\cite{OpenAIEG2026} concerns one concrete group.
Statement comparisons with these projects supply no formal verification of
our deductions. Section~\ref{sec:checks} specifies the finite controls. Python
3.12.3 scripts and output accompany the private review materials. No public code deposit is claimed.

\section{Graphical small cancellation and continuity in marked groups}\label{sec:marked}

We begin by specifying the data of Brown and Leary~\cite[Definition~1.1,
Theorem~1.2, Proposition~1.3, and Corollary~1.4]{BrownLeary2025}.

\begin{definition}\label{def:spectacular-and-gs}
A \emph{spectacular complex}~\cite[Definition~1.1]{BrownLeary2025} is a finite
two-dimensional CW complex $K$ (having at least one two-cell, called a
\emph{polygon}) satisfying seven properties:
\begin{enumerate}
\item the one-skeleton $K^1$ is a simplicial graph (no self-loops or parallel
edges);
\item for each polygon $P$ of $K$, the attaching map $\partial P \to K^1$ is
an embedding of a circle of perimeter $\ell_P$ edges;
\item every edge path in $K^1$ between distinct vertices of valence at least
three has length at least $5$;
\item the girth $g$ of $K^1$ satisfies $g \ge 13$ (note $g < \infty$ since
$\partial P \hookrightarrow K^1$);
\item every polygon perimeter satisfies $\ell_P > 2g$;
\item for distinct polygons $P \ne Q$, every connected component of
$\partial P \cap \partial Q$ contains strictly fewer than
$\min\{\ell_P/6,\, \ell_Q/6\}$ edges; and
\item $K$ is integrally acyclic, $\widetilde{H}_*(K;\Z) = 0$.
\end{enumerate}
Orient each one-cell of $K^1$ once and for all to obtain a finite alphabet
$\mathcal{E}$ of positive edge generators, identifying the reverse orientation
of $e \in \mathcal{E}$ with $e^{-1}$ in the free group $F(\mathcal{E})$. For
any directed edge path $\gamma = (e_1,\dots,e_\ell)$ in $K^1$
($e_i \in \mathcal{E} \cup \mathcal{E}^{-1}$) and any $n \in \Z \setminus \{0\}$,
define
\begin{equation}\label{eq:power-word}
  w_n(\gamma) := e_1^n e_2^n \cdots e_\ell^n \in F(\mathcal{E}),
\end{equation}
so reversing $\gamma$ inverts $w_n(\gamma)$ and cancelling a backtrack
$e e^{-1}$ cancels $e^n e^{-n} = 1$. Fix an infinite subset
$D \subseteq \Z \setminus \{0\}$ (denoted $\mathcal{Z}$ in~\cite{BrownLeary2025}).
For each subset $S \subseteq D$, let $H(S)$ be the group generated by
$\mathcal{E}$ subject to
\begin{equation}\label{eq:hs-presentation}
  \begin{aligned}
    w_n(\partial P) &= 1 &&\quad (n \in D \setminus S,\ P \text{ a polygon of } K),\\
    w_n(\gamma) &= 1 &&\quad (n \in S,\ \gamma \text{ a simple directed edge cycle in } K^1).
  \end{aligned}
\end{equation}
Since each embedded polygon boundary $\partial P$ is itself a simple edge
cycle in $K^1$, the polygon relations $w_n(\partial P) = 1$ hold in $H(S)$ for
\emph{every} $n \in D$. For each polygon $P$ with boundary edge tuple
$\partial P = (a_1,\dots,a_{\ell_P})$, let
\[
  B_P := \bigl\langle a_1,\dots,a_{\ell_P} \;\big|\; w_n(\partial P) = 1\ (n \in D)\bigr\rangle.
\]
By~\cite[Theorem~1.2 and Proposition~3.3]{BrownLeary2025}, the graphical
presentation of $H(S)$ satisfies the graphical $C'(1/6)$ small cancellation
condition, the natural map $B_P \to H(S)$ on boundary edges is injective for
every $S \subseteq D$, and for $S \subseteq T \subseteq D$ the identity on
$\mathcal{E}$ induces a surjection $\pi_{S,T} : H(S) \twoheadrightarrow H(T)$
whose kernel intersects the image of each $B_P$ trivially, so $\pi_{S,T}$
restricts to the canonical identification of $B_P$ in $H(S)$ and $H(T)$.
Finally, choose and fix once for all $S$ an embedding
$\kappa_P : B_P \hookrightarrow E_P$ of each polygon group into a group $E_P$
of type $\mathrm{F}$ (such embeddings exist if and only if $D$ is recursively
enumerable~\cite[Section~5]{BrownLeary2025}), and define $G(S)$ to be the
fundamental group of the finite star graph of groups with central vertex group
$H(S)$, edge groups $B_P$, and outer leaf groups $E_P$.
\end{definition}

Observe directly from the star presentation why $G(\varnothing)$, and hence
$G(S)$ for every finite $S \subseteq D$, is finitely presented (in fact
$G(\varnothing)$ has type $\mathrm{F}$~\cite[Proposition~1.3]{BrownLeary2025}):
every defining relator $w_n(\partial P) = 1$ ($n \in D$) of $H(\varnothing)$
already holds inside $B_P$ and hence inside $E_P$ via $\kappa_P$, so
$G(\varnothing)$ is presented by the free product of $F(\mathcal{E})$ and
the finitely many finitely presented groups $E_P$, modulo the finitely many
identifications of boundary letters with their leaf images. Adjoining the finitely
many simple-cycle relations $w_n(\gamma) = 1$ for $n$ in a finite set
$S \subseteq D$ preserves finite presentability.

\begin{lemma}\label{lem:word-locality}
Let $u \in F(\mathcal{E})$ be a word of length $r \ge 0$ in
$\mathcal{E} \cup \mathcal{E}^{-1}$. Whether $u$ represents the identity in
$H(S)$ depends only on $S \cap \{n \in D : g|n| < 2r\}$. In particular, the
set $\{S \subseteq D : [u]_{H(S)} = 1\}$ is clopen in $\{0,1\}^D$.
\end{lemma}

\begin{proof}
We proceed by strong induction on $r$. After free and cyclic reduction (which
does not increase length and preserves triviality at every parameter $S$), we
may assume $u$ is freely and cyclically reduced; if $u$ is empty, $[u]_{H(S)} = 1$
for all $S$ and no coordinates of $D$ are needed. Suppose $u$ is nonempty of
length $r \ge 1$ and $[u]_{H(S)} = 1$ for a given $S \subseteq D$. Because the
graphical presentation~\eqref{eq:hs-presentation} satisfies $C'(1/6)$, its
Cayley graph has the graphical Dehn property~\cite[Theorem~2.7,
Definition~2.11, Proposition~3.1 and proof of Proposition~3.3]{BrownLeary2025}.
Up to rotating $u$, the word contains a subword $p$ spelling strictly more
than half of a simple cycle $c$ in a defining graphical relator. A rotation
conjugates the represented element and preserves triviality. In degree
$n \in D$, each graphical relator is the $|n|$-fold edge subdivision either of
a polygon boundary $\partial P$ ($n \in D \setminus S$, cycle length
$\ell_P |n| > 2g|n|$) or of $K^1$ ($n \in S$, every simple cycle having length
at least $g|n|$). Hence $|c| \ge g|n|$ and
\[
  r \ge |p| > \tfrac{1}{2}|c| \ge \tfrac{1}{2}g|n|,
\]
so $g|n| < 2r$. If $T \subseteq D$ agrees with $S$ on
$\{m \in D : g|m| < 2r\}$, then the same degree-$n$ graphical relator belongs
to the defining presentation of $H(T)$ (indeed, polygon relators hold at every
parameter and $n \in S \Leftrightarrow n \in T$). Replacing $p$ in $u$ by the
inverse of the complementary arc of $c$ yields a word $u'$ of length
$r' < r$ representing the same element as the rotated word in both $H(S)$ and $H(T)$.
Since $\{m \in D : g|m| < 2r'\} \subseteq \{m \in D : g|m| < 2r\}$, the
induction hypothesis gives $[u']_{H(T)} = 1$ and hence $[u]_{H(T)} = 1$.
Interchanging $S$ and $T$ gives the converse. Since $D \subseteq \Z \setminus \{0\}$
and $g \ge 13$, the set $\{n \in D : g|n| < 2r\}$ is finite, so triviality of
$u$ defines a finite union of clopen cylinders in $\{0,1\}^D$.
\end{proof}

\begin{lemma}\label{lem:bp-membership}
Fix a word $u \in F(\mathcal{E})$ and a polygon $P$ of $K$. The set of
parameters $S \subseteq D$ for which $[u]_{H(S)}$ belongs to the subgroup
$B_P \le H(S)$ is clopen in $\{0,1\}^D$, and there exists a fixed abstract
element $b \in B_P$ (independent of $S$) such that $[u]_{H(S)}$ represents $b$
at every parameter $S$ where membership holds.
\end{lemma}

\begin{proof}
Consider the natural projection $\pi_{S,D} : H(S) \twoheadrightarrow H(D)$,
and let $\bar{u} := [u]_{H(D)} \in H(D)$, which is independent of $S$. Let
$\iota_{P,S} : B_P \hookrightarrow H(S)$ denote the canonical boundary
embedding, so $\pi_{S,D} \circ \iota_{P,S} = \iota_{P,D}$ by~\cite[Theorem~1.2]{BrownLeary2025}.
If $\bar{u} \notin \iota_{P,D}(B_P)$, then $[u]_{H(S)} \notin \iota_{P,S}(B_P)$
for every $S \subseteq D$ (otherwise applying $\pi_{S,D}$ would place
$\bar{u}$ in $\iota_{P,D}(B_P)$), so the membership set is empty and hence
clopen. In this case take $b=1$.

Suppose instead that $\bar{u} \in \iota_{P,D}(B_P)$. Because $\iota_{P,D}$ is
injective, there is a unique element $b \in B_P$ with $\iota_{P,D}(b) = \bar{u}$.
Fix once and for all a word $v$ in the boundary edges of $\partial P$
representing $b$ in $B_P$, so $[v]_{H(S)} = \iota_{P,S}(b)$ for every
$S \subseteq D$. If $[u v^{-1}]_{H(S)} = 1$, then
$[u]_{H(S)} = [v]_{H(S)} = \iota_{P,S}(b) \in \iota_{P,S}(B_P)$. Conversely,
if $[u]_{H(S)} = \iota_{P,S}(b')$ for some $b' \in B_P$, applying $\pi_{S,D}$
gives $\bar{u} = \iota_{P,D}(b')$, whence $b' = b$ by injectivity of
$\iota_{P,D}$ and therefore $[u v^{-1}]_{H(S)} = 1$. Thus membership of
$[u]_{H(S)}$ in $B_P$ is equivalent to $[u v^{-1}]_{H(S)} = 1$ for the fixed
word $u v^{-1} \in F(\mathcal{E})$ and, whenever it holds, yields the same
element $b \in B_P$. Lemma~\ref{lem:word-locality} applied to $u v^{-1}$
completes the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:marked-continuity}]
First choose a standard finite generating tuple $\underline{g}$ of
$G(\varnothing)$ consisting of $\mathcal{E}$ together with a fixed finite
generating tuple $\mathcal{X}_P$ for each of the finitely many leaf groups
$E_P$. Every word $W$ in the letters of $\underline{g}$ and their inverses can
be written canonically as a closed loop based at the central vertex $v_0$ of
the star graph of groups:
\[
  W \equiv (u_0,\, \varepsilon_{P_1}^+,\, z_1,\, \varepsilon_{P_1}^-,\, u_1,\,
  \dots,\, \varepsilon_{P_q}^+,\, z_q,\, \varepsilon_{P_q}^-,\, u_q),
\]
where $\varepsilon_P^\pm$ traverses the star edge to leaf $P$ and back, each
$u_j \in F(\mathcal{E})$ is a central word, and each
$z_j \in F(\mathcal{X}_{P_j})$ is a leaf word. A pinch reduction removes
either:
\begin{enumerate}
\item a leaf excursion $(\varepsilon_P^+, z, \varepsilon_P^-)$ when
$[z]_{E_P} \in \kappa_P(B_P)$, replacing
$(u_{j-1}, \varepsilon_P^+, z, \varepsilon_P^-, u_j)$ by $u_{j-1} w_b u_j$ for
a fixed boundary word $w_b \in F(\mathcal{E})$ representing the unique
$b \in B_P$ with $\kappa_P(b) = [z]_{E_P}$; or
\item a central return $(\varepsilon_P^-, u, \varepsilon_P^+)$ between two
excursions to the \emph{same} leaf $P$ when $[u]_{H(S)} \in \iota_{P,S}(B_P)$,
replacing $(z_j, \varepsilon_P^-, u, \varepsilon_P^+, z_{j+1})$ by
$z_j \tilde{z}_b z_{j+1}$ for a fixed leaf word
$\tilde{z}_b \in F(\mathcal{X}_P)$ representing $\kappa_P(b)$, where
$b \in B_P$ satisfies $\iota_{P,S}(b) = [u]_{H(S)}$.
\end{enumerate}
Note that leaf pinch tests and replacement words $w_b$ do not depend on $S$ at
all, while by Lemma~\ref{lem:bp-membership} each central pinch test is locally
constant in $S$ and produces a parameter-independent element $b \in B_P$ (and
hence a fixed replacement word $\tilde{z}_b$) throughout a clopen
neighbourhood of any parameter where it succeeds.

Fix $S_0 \subseteq D$ and perform pinch reductions sequentially (say leftmost
first) at $S_0$. Because each pinch decreases the number $2q$ of edge
traversals by two, the process terminates after at most $q$ steps in a fixed
sequence $W'$ that admits no further pinches at $S_0$. Intersecting the
finitely many clopen neighbourhoods of $S_0$ on which each executed central
pinch succeeds (with the same transferred element of $B_P$) and each remaining
same-leaf central return $(\varepsilon_P^-, u', \varepsilon_P^+)$ in $W'$
fails to lie in $B_P$, we obtain a clopen neighbourhood
$\mathcal{U} \subseteq \{0,1\}^D$ of $S_0$ on which $W$ and $W'$ represent the
same element of $G(S)$ and $W'$ is reduced in the sense of Serre~\cite[Chapter~I,
Section~5.2, Theorem~11]{Serre1980}. If $W'$ has positive edge length
$2q' > 0$, the graph-of-groups normal form theorem ensures that $W'$
represents a nontrivial element of $G(S)$ for every $S \in \mathcal{U}$. If
$2q' = 0$, then $W' = (u_*)$ is a single fixed central word
$u_* \in F(\mathcal{E})$; since $H(S)$ embeds into $G(S)$ as a vertex group,
$W'$ is trivial in $G(S)$ if and only if $[u_*]_{H(S)} = 1$, which is constant
on a clopen subneighbourhood of $S_0$ by Lemma~\ref{lem:word-locality}. Thus
triviality of $W$ in $G(S)$ is locally constant on $\{0,1\}^D$.

Now let $\underline{y} = (y_1,\dots,y_m)$ be \emph{any} finite generating
tuple of $G(\varnothing)$. Express each $y_i$ in $G(\varnothing)$ as a fixed
word $W_i(\underline{g})$. Because $G(\varnothing) \twoheadrightarrow G(S)$ is
a homomorphism, a word $w(y_1,\dots,y_m) \in F_m$ vanishes on
$\bar{\underline{y}}_S$ in $G(S)$ if and only if $w(W_1(\underline{g}),\dots,W_m(\underline{g}))$
vanishes on $\bar{\underline{g}}_S$ in $G(S)$, which is clopen in $S$. Hence
$\Phi : \{0,1\}^D \to \Gsp_m$ is continuous. Conversely, because
$\underline{y}$ generates $G(\varnothing)$, each edge generator
$e \in \mathcal{E}$ equals a fixed word $U_e(\underline{y})$ in
$G(\varnothing)$ and hence in every quotient $G(S)$. Choose a simple directed
cycle $\gamma = (e_1,\dots,e_g)$ in $K^1$ of length equal to the girth $g$ of
$K^1$. By the proof of~\cite[Theorem~1.2, pp.~19--20, and Corollary~1.4, pp.~22--23]{BrownLeary2025}
and the embedding $H(S) \hookrightarrow G(S)$, for every $n \in D$ the fixed
word $U_{e_1}(\underline{y})^n \cdots U_{e_g}(\underline{y})^n \in F_m$
evaluates to $1$ in $G(S)$ if and only if $n \in S$. Thus $\Phi$ is injective.

Since $D$ is countably infinite, $\{0,1\}^D$ is a nonempty compact Hausdorff
Cantor space without isolated points, and $\Gsp_m$ is Hausdorff (and clopen in
$\Gsp$), so $\Phi$ is a homeomorphism onto a nonempty closed perfect subset
$\mathcal{S} = \Phi(\{0,1\}^D) \subseteq \Gsp$. Finite subsets of $D$ are
dense in $\{0,1\}^D$, and for every finite $S \subseteq D$ the group $G(S)$ is
finitely presented~\cite[Corollary~1.4]{BrownLeary2025}. Therefore
$\mathcal{S}$ contains a dense subset of finitely presented groups. By
Minasyan, Osin, and Witzel~\cite[Corollary~1.2]{MinasyanOsinWitzel2021},
every comeagre subset of $\mathcal{S}$---and hence, via the homeomorphism
$\Phi$, every comeagre subset of $\{0,1\}^D$---contains $2^{\aleph_0}$
quasi-isometry classes. Every $G(S)$ has type $\FP$
by~\cite[Corollary~1.4]{BrownLeary2025}.
\end{proof}

\section{Adams's subgroup, presentation kernels, and Brown's question}\label{sec:kernels}

Howie and Schneebeli~\cite[Sections~1.2 and~3.1, pp.~73 and~84]{HowieSchneebeli1983}
describe the locally indicable residual and identify it with Adams's subgroup.
We give a finite-exponent proof starting from Definition~\ref{def:dimensions-and-spaces}(3).

\begin{lemma}\label{lem:adams-union}
For every group $N$, the quotient $N/\A(N)$ is locally indicable, so $\A(N)$
is the unique smallest normal subgroup of $N$ with locally indicable quotient.
Moreover, $\A(N)$ is a characteristic subgroup of $N$ and coincides with the
union of all finitely generated subgroups $H \le N$ whose abelianization
$H_{\mathrm{ab}} = H/[H,H]$ is finite.
\end{lemma}

\begin{proof}
Let $\mathcal{K}$ be the set of all normal subgroups $K \trianglelefteq N$
such that $N/K$ is locally indicable. Every homomorphism $\varphi : N \to Q$
into a locally indicable group factors through the locally indicable subgroup
$\operatorname{im}\varphi \cong N/\ker\varphi$, so
$\A(N) = \bigcap_{K \in \mathcal{K}} K$ and $N/\A(N)$ embeds into
$\prod_{K \in \mathcal{K}} (N/K)$. Any nontrivial finitely generated subgroup
$H \le N/\A(N)$ contains an element $h \ne 1$, which has nontrivial image in
$N/K$ for some $K \in \mathcal{K}$; the image of $H$ in $N/K$ is then a
nontrivial finitely generated subgroup of $N/K$, so maps onto $\Z$, proving
that $N/\A(N)$ is locally indicable.

Now let $A \subseteq N$ be the union of all finitely generated subgroups
$H \le N$ with finite abelianization (equivalently, $\Hom(H,\Z) = 0$). Note
$\{1\} \subseteq A$. If $H_1, H_2 \le N$ are finitely generated with
$\Hom(H_1,\Z) = \Hom(H_2,\Z) = 0$, then $H = \langle H_1,H_2 \rangle$ is
finitely generated and every homomorphism $H \to \Z$ vanishes on $H_1$ and
$H_2$, hence on $H$; thus $H_{\mathrm{ab}}$ is finite and $H \subseteq A$. The
family is therefore directed, so $A$ is a characteristic subgroup of $N$.
Every homomorphism from $N$ to a locally indicable group kills each such $H$,
whence $A \subseteq \A(N)$.

To see $\A(N) \subseteq A$, it suffices to show that $N/A$ is locally
indicable. Let $\bar{H} = \langle x_1 A,\dots,x_d A \rangle \le N/A$ be a
finitely generated subgroup admitting no surjection onto $\Z$. Then
$\bar{H}_{\mathrm{ab}}$ is a finite abelian group of some exponent $m \ge 1$,
so for each $1 \le i \le d$ we have $(x_i A)^m \in [\bar{H},\bar{H}]$. Write
$(x_i A)^m = \prod_{j=1}^{r_i} [u_{i,j} A, v_{i,j} A]$ for words
$u_{i,j}, v_{i,j}$ in $x_1,\dots,x_d$. Then each element
\[
  b_i := x_i^m \Bigl(\prod_{j=1}^{r_i} [u_{i,j}, v_{i,j}]\Bigr)^{-1} \in N
\]
lies in $A$. By directedness, $\{b_1,\dots,b_d\}$ is contained in a single
finitely generated subgroup $B \le A$ with $\Hom(B,\Z) = 0$. Set
$\widetilde{H} := \langle B, x_1,\dots,x_d \rangle \le N$. For any
homomorphism $\psi : \widetilde{H} \to \Z$, we have $\psi(B) = \{0\}$ and
$\psi([u_{i,j}, v_{i,j}]) = 0$ because $\Z$ is torsion-free and abelian, so
$m\psi(x_i) = \psi(b_i) = 0$ and thus $\psi(x_i) = 0$ for all $i$. Hence
$\Hom(\widetilde{H},\Z) = 0$, so $\widetilde{H} \subseteq A$, giving
$x_1,\dots,x_d \in A$ and $\bar{H} = \{1\}$. Therefore $N/A$ is locally
indicable and $\A(N) = A$.
\end{proof}

We now prove the general presentation-kernel obstruction stated in
Theorem~\ref{thm:kernel-and-bl-gap}(1).

\begin{theorem}\label{thm:finite-closure}
Assume the kernel assertion of~\cite[Corollary~C]{BIKM2026}. Let
$p : F \twoheadrightarrow G$ be a surjective group homomorphism from a
finitely presented group $F$ onto $G$ with kernel $N = \ker p$. If some
finite-index subgroup $U \le G$ satisfies $\gd U \le 2$, then there exists a
finite subset $T \subseteq N$ satisfying
$\A(N) \subseteq \ncl{T}_F \subseteq N$. In particular, if $N$ is normally
generated in $F$ by finitely generated subgroups of $N$ with finite
abelianization, then $G$ is finitely presented.
\end{theorem}

\begin{proof}
Suppose first that $\gd G \le 2$, and choose a connected aspherical CW complex
$X$ of dimension at most two with a base $0$-cell $x_0 \in X^0$ and an
identification $\pi_1(X,x_0) = G$. Fix a finite presentation
$F = \langle s_1,\dots,s_m \mid r_1,\dots,r_k \rangle$ with finite
presentation two-complex $(Y,y_0)$. Map $y_0 \mapsto x_0$, send each one-cell
$s_i$ to a based loop representing $p(s_i) \in \pi_1(X,x_0)$, and extend over
each two-cell $r_j$ using $p(r_j) = 1$ in $\pi_1(X,x_0)$ to obtain a
continuous based map $f : (Y,y_0) \to (X,x_0)$ with $f_* = p$. Since $Y$ is
compact, $f(Y)$ lies in a finite CW subcomplex $X_1 \subseteq X$~\cite[Proposition~A.1]{Hatcher2002};
since $Y$ is connected and $x_0 \in f(Y)$, $f(Y)$ lies in the connected
component $X_0$ of $X_1$ containing $x_0$, which is a finite connected CW
subcomplex of $X$ of dimension at most two. Thus $p$ factors as
\[
  F \xrightarrow{\;a\;} B := \pi_1(X_0,x_0) \xrightarrow{\;b\;} \pi_1(X,x_0) = G,
\]
where $b$ is induced by the inclusion $X_0 \hookrightarrow X$. By the assumed
kernel assertion of~\cite[Corollary~C]{BIKM2026}, $\ker b$ is locally
indicable (even when $X$ is infinite). Since $b(a(N)) = p(N) = \{1\}$, we have
$a(N) \subseteq \ker b$, so $a|_N : N \to \ker b$ kills $\A(N)$ and hence
$\A(N) \subseteq \ker a$.

Because $X_0$ is a finite connected CW complex, $B$ admits a finite
presentation $B = \langle u_1,\dots,u_q \mid w_1,\dots,w_t \rangle$ with
quotient map $\pi_B : F(u_1,\dots,u_q) \twoheadrightarrow B$. Since
$p : F \twoheadrightarrow G$ is surjective, for each $1 \le \alpha \le q$ we
may choose $\hat{u}_\alpha \in F$ with $p(\hat{u}_\alpha) = b(\pi_B(u_\alpha))$;
let $\tilde{c} : F(u_1,\dots,u_q) \to F$ be the homomorphism sending
$u_\alpha \mapsto \hat{u}_\alpha$, so $p \circ \tilde{c} = b \circ \pi_B$. For
each relator $w_\beta$ ($1 \le \beta \le t$), we have
$p(\tilde{c}(w_\beta)) = b(\pi_B(w_\beta)) = 1$, so
$\tilde{c}(w_\beta) \in N$. For each generator $s_i$ ($1 \le i \le m$) of $F$,
choose a word $v_i \in F(u_1,\dots,u_q)$ with $\pi_B(v_i) = a(s_i)$; then
$p(\tilde{c}(v_i)) = b(a(s_i)) = p(s_i)$, so $\tilde{c}(v_i)s_i^{-1} \in N$.
Set
\[
  T := \{\tilde{c}(w_\beta) : 1 \le \beta \le t\}
       \cup \{\tilde{c}(v_i)s_i^{-1} : 1 \le i \le m\} \subseteq N.
\]
Then $T$ is finite, and composing $\tilde{c}$ with the quotient
$q_T : F \twoheadrightarrow F/\ncl{T}_F$ kills every $w_\beta$, so induces a
homomorphism $c : B \to F/\ncl{T}_F$ satisfying
$c(a(s_i)) = c(\pi_B(v_i)) = q_T(\tilde{c}(v_i)) = q_T(s_i)$ for every
$1 \le i \le m$. Hence $c \circ a = q_T$, which gives
$\A(N) \subseteq \ker a \subseteq \ker q_T = \ncl{T}_F \subseteq N$.

Now let $U \le G$ be an arbitrary finite-index subgroup with $\gd U \le 2$.
Put $F_U := p^{-1}(U) \le F$. Because $p$ is surjective, $[F : F_U] = [G : U] < \infty$,
so $F_U$ is finitely presented by finite-sheeted covering theory on $Y$, and
$\ker(p|_{F_U} : F_U \twoheadrightarrow U) = N \cap F_U = N$. Applying the
preceding case to $p|_{F_U} : F_U \twoheadrightarrow U$ gives a finite subset
$T \subseteq N$ with
$\A(N) \subseteq \ncl{T}_{F_U} \subseteq \ncl{T}_F \subseteq N$.

Finally, suppose $N = \ncl{\bigcup_{i \in I} H_i}_F$ where each $H_i \le N$ is
finitely generated with finite abelianization. By Lemma~\ref{lem:adams-union},
each $H_i$ lies in $\A(N)$, and $\A(N)$ is characteristic in $N \trianglelefteq F$,
hence normal in $F$. Thus $N \subseteq \A(N) \subseteq \ncl{T}_F \subseteq N$,
so $G \cong F/\ncl{T}_F$ is obtained from the finite presentation of $F$ by
adjoining the finite list $T$, and is therefore finitely presented.
\end{proof}

To clarify the sharpness of the hypothesis $\A(N) = N$ in
Theorem~\ref{thm:finite-closure}, we compare it with the homological
condition $\FP_2(\Q)$ (compare~\cite[Chapter~I]{Bieri1981}
and~\cite[Chapter~VIII, Section~4]{KSBrown1982}).

\begin{proposition}\label{prop:fp2-rational}
A group $G$ is of type $\FP_2(\Q)$ if and only if there exists a surjective
homomorphism $p : F \twoheadrightarrow G$ from a finitely presented group $F$
whose kernel $N = \ker p$ satisfies $H_1(N;\Q) = 0$.
\end{proposition}

\begin{proof}
If $p : F \twoheadrightarrow G$ has finitely presented source $F$ with finite
presentation two-complex $W$ and $H_1(N;\Q) = 0$, let $\widetilde{W}_G$ be the
regular $G$-cover of $W$, so $\pi_1(\widetilde{W}_G) \cong N$ and
$H_1(\widetilde{W}_G;\Q) \cong H_1(N;\Q) = 0$. Then
$C_2(\widetilde{W}_G;\Q) \to C_1(\widetilde{W}_G;\Q) \to C_0(\widetilde{W}_G;\Q) \to \Q \to 0$
is exact with finite-rank free $\Q G$-modules in degrees $0,1,2$; continuing
leftward by any free $\Q G$-resolution of $\ker\partial_2$ shows that $G$ has
type $\FP_2(\Q)$.

Conversely, assume $G$ has type $\FP_2(\Q)$, and let
$P_2 \to P_1 \to P_0 \to \Q \to 0$ be exact with $P_0,P_1,P_2$ finitely
generated projective left $\Q G$-modules. For epimorphisms from projectives
$P,P'$ to the same module, their pullback splits both ways as
$\ker(P\to C)\oplus P'\cong\ker(P'\to C)\oplus P$, where $C$ denotes that
module (Schanuel's lemma). Applying this to $\Q G\to\Q$ and $P_0\to\Q$
shows that the augmentation ideal $I_{\Q G}$ is finitely generated, since
$\ker(P_0\to\Q)$ is an image of $P_1$. Writing each generator as a
$\Q G$-linear combination of elements $g - 1$ ($g \in G$) supplies a finite
tuple $(s_1,\dots,s_m)$ in $G$ such that $\{s_i - 1\}$ generates $I_{\Q G}$;
these elements generate $G$, since for $H = \langle s_1,\dots,s_m \rangle$ the
quotient $\Q G / \sum_i \Q G(s_i - 1) \cong \Q[G/H]$ equals $\Q$ only when
$H = G$. Form the directed Cayley one-complex $Y_1$ with $0$-cells $G$ and one
free left $G$-orbit of $1$-cells $G \times \{1,\dots,m\}$, attaching $(g,i)$
from $g$ to $g s_i$ (retaining free $\Q G$-bases even if some $s_i$ has order
one or two). Then $0 \to Z_1(Y_1;\Q) \to C_1(Y_1;\Q) \to C_0(Y_1;\Q) \to \Q \to 0$
is exact. Apply the same argument to $C_1\oplus P_0$ and $P_1\oplus C_0$
mapping onto the isomorphic modules $I_{\Q G}\oplus P_0$ and
$\ker(P_0\to\Q)\oplus C_0$. Their kernels are $Z_1(Y_1;\Q)$ and an image
of $P_2$, so $Z_1(Y_1;\Q)$ is finitely generated. Each generator lies in a finite graph
$Y_0 \subseteq Y_1$. Here contracting a spanning forest of $Y_0$
expresses that generator as a $\Q$-linear combination of closed edge paths. Translate each path to start at $1$, preserving the module span.
Attaching free $G$-orbits of two-cells along the resulting finite list of
closed paths based at $1 \in G$ produces the regular $G$-cover of a finite
presentation two-complex for a finitely presented group $F \twoheadrightarrow G$
whose kernel $N$ satisfies $H_1(N;\Q) = 0$.
\end{proof}

\begin{remark}\label{rem:hnn-locally-free}
Vanishing of $H_1(N;\Q)$, or even integral perfection $[N,N] = N$, does
\emph{not} imply $\A(N) = N$. Indeed, in the rank-two free group
$F_2 = \langle u,v \rangle$, use $[x,y]=xyx^{-1}y^{-1}$ and put
$v_j=u^jvu^{-j}$. The elements $v_0,v_1,v_2$ freely generate, since a
product of nonzero powers with distinct successive indices has nonzero
intervening powers of $u$ after expansion. Replacing $v_i$ by $v_iv_0^{-1}$
for $i=1,2$ is a basis change. Thus $c_1=[u,v]$ and $c_2=[u^2,v]$ freely
generate, giving an injection $\phi:F_2\hookrightarrow [F_2,F_2]$ with
$u\mapsto c_1$, $v\mapsto c_2$. In the ascending HNN extension
\[
  F := \bigl\langle u,v,t \;\big|\; t u t^{-1} = [u,v],\; t v t^{-1} = [u^2,v] \bigr\rangle,
\]
the homomorphism $p : F \twoheadrightarrow \Z$ sending $t \mapsto 1$ and
$u,v \mapsto 0$ has finitely presented source and kernel
$N = \bigcup_{m \ge 0} t^{-m} F_2 t^m$. Every element of $t^{-m} F_2 t^m$
equals $t^{-(m+1)}(t x t^{-1})t^{m+1} \in t^{-(m+1)}[F_2,F_2]t^{m+1} \subseteq [N,N]$,
so $N$ is nontrivial and perfect ($H_1(N;\Z) = H_1(N;\Q) = 0$). Yet every
finitely generated subgroup of $N$ lies in some $t^{-m} F_2 t^m \cong F_2$ and
is therefore free, so $N$ is locally free and $\A(N) = \{1\} \ne N$. Thus
Theorem~\ref{thm:finite-closure} does not assert that every group of type
$\FP_2(\Q)$ with geometric dimension at most two is finitely presented.
Compare also Grenfell~\cite[Proposition~3]{Grenfell2026}, which characterizes
$\gd \Gamma = 2$ for \emph{finitely presented} groups $\Gamma$ of $\cd \Gamma = 2$
under~\cite[Corollary~C]{BIKM2026} by the deficiency equality
$\operatorname{def}\Gamma = b_1(\Gamma) - b_2(\Gamma)$, whereas
Theorem~\ref{thm:finite-closure} obstructs virtual $\gd \le 2$ for quotients
that fail finite presentability.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:kernel-and-bl-gap}]
Part~(1) is Theorem~\ref{thm:finite-closure}. For part~(2), take
$F = G(\varnothing)$, which is finitely presented~\cite[Proposition~1.3 and
Corollary~1.4]{BrownLeary2025}, and let $p : F \twoheadrightarrow G(S)$ be the
natural epimorphism with kernel $N = \ker p$. Fix a base vertex $v_0 \in K^0$.
For each $n \in S \subseteq D$, sending a based directed edge loop
$\gamma = (e_1,\dots,e_\ell)$ at $v_0$ in $K^1$ to
$w_n(\gamma) = e_1^n \cdots e_\ell^n$ cancels backtracks $e^n e^{-n} = 1$ and
sends every polygon boundary conjugate $\alpha \cdot \partial P \cdot \bar{\alpha}$
to $w_n(\alpha)w_n(\partial P)w_n(\alpha)^{-1} = 1$ in $H(\varnothing)$
(because $w_n(\partial P) = 1$ holds in $H(\varnothing)$ for every $n \in D$,
positive or negative). Hence $\gamma \mapsto [w_n(\gamma)]_{H(\varnothing)}$
descends to a group homomorphism
\[
  \psi_n : \pi_1(K,v_0) \longrightarrow H(\varnothing) \hookrightarrow G(\varnothing) = F.
\]
Since $K$ is finite and integrally acyclic, $\pi_1(K,v_0)$ is finitely
generated and perfect, so its image $M_n := \psi_n(\pi_1(K,v_0)) \le F$ is
finitely generated and perfect. Every reduced based edge loop in $K^1$
decomposes inductively into conjugates of simple directed cycles in $K^1$, and
conversely every simple directed cycle in the connected graph $K^1$ is
conjugate to a based loop at $v_0$; therefore $\ncl{M_n}_{H(\varnothing)}$
coincides with the normal closure in $H(\varnothing)$ of
$\{w_n(\sigma) : \sigma \text{ a simple cycle in } K^1\}$. Passing to the star
presentation of $F = G(\varnothing)$, killing $\bigcup_{n \in S} M_n$ turns
$H(\varnothing)$ into $H(S)$ while keeping all leaf presentations $E_P$ and
edge amalgamations along $B_P$ intact, so
$N = \ncl{\bigcup_{n \in S} M_n}_F$.

Suppose $S \subseteq D$ is infinite. If some finite-index subgroup
$U \le G(S)$ had $\gd U \le 2$, Theorem~\ref{thm:finite-closure} would imply
that $G(S)$ is finitely presented, contradicting~\cite[Corollary~1.4]{BrownLeary2025}.
Thus $\gd U \ge 3$ for every finite-index subgroup $U \le G(S)$. Now assume in
addition that $\gd E_P = 2$ for every polygon $P$. By~\cite[Corollary~1.4]{BrownLeary2025},
$\cd G(S) = 2$, so every finite-index subgroup $U \le G(S)$ satisfies
$\cd U \le \cd G(S) = 2$. By the Stallings--Swan
theorem~\cite{Stallings1968,Swan1969}, $\cd U \le 1$ would make $U$ free and
force $\gd U \le 1$, contradicting $\gd U \ge 3$.
Hence $\cd U = 2$, and the Eilenberg--Ganea bound
$\gd U \le \max\{3,\cd U\} = 3$~\cite{EilenbergGanea1957} yields $\gd U = 3$.

Finally, the recursively enumerable subsets of $D$ form a countable set of
points in $\{0,1\}^D$, including all finite subsets. Since this space has
no isolated points and each singleton is closed, each such point forms a
nowhere dense set. Thus the complement
$\mathcal{C}=\{S\subseteq D:S\text{ is not recursively enumerable}\}$
is comeagre in $\{0,1\}^D$. By Theorem~\ref{thm:marked-continuity},
$\{G(S) : S \in \mathcal{C}\}$ spans $2^{\aleph_0}$ quasi-isometry classes of
groups of type $\FP$; by~\cite[Corollary~1.4]{BrownLeary2025}, for
$S \in \mathcal{C}$ the group $G(S)$ embeds in no finitely presented group;
and since every $S \in \mathcal{C}$ is infinite, every finite-index subgroup
of $G(S)$ satisfies~\eqref{eq:bl-virtual-dim}.
\end{proof}

We conclude this section by recording the precise relationship to Brown's
thesis question~\cite[Chapter~3, Open Question~3.33]{BrownThesis}.

\begin{proposition}\label{prop:brown-question}
Assume the kernel assertion of~\cite[Corollary~C]{BIKM2026}. Fix an integer
$k \ge 2$, let $D = \{k^i : i \in \N\}$, and let $K$ be obtained by
subdividing every edge of the $9$-vertex, $36$-edge, $28$-heptagon
pre-suitable complex $K_2$ of~\cite[Section~7]{BrownLeary2025} into $d \ge 11$
edges. For each polygon $P$ of $K$ with boundary edge cycle
$(a_1,\dots,a_{7d})$, define the outer leaf group
\begin{equation}\label{eq:brown-leaf}
  E_P := \bigl\langle a_1,\dots,a_{7d}, t_P \;\big|\;
         a_1 a_2 \cdots a_{7d} = 1,\;
         t_P a_j t_P^{-1} = a_j^k\ (1 \le j \le 7d)\bigr\rangle.
\end{equation}
Then $K$ satisfies both the spectacularity conditions
of~\cite[Definition~1.1]{BrownLeary2025} and the suitability and
very-suitability conditions of~\cite[Chapter~2, Definitions~1.5 and~1.8, and
Chapter~3, Section~1.4]{BrownThesis}; each $E_P$ has a finite aspherical
two-dimensional presentation complex with $\gd E_P = 2$; and for every
infinite subset $I \subseteq \N$ and $S = \{k^i : i \in I\}$, the resulting
group $G(S)$ is Brown's group $G(I)$ in the convention
of~\cite[Chapter~3, Definition~1.1]{BrownThesis} and satisfies $\cd U = 2$
and $\gd U = 3$ for every finite-index
subgroup $U \le G(S)$. In particular, Brown's Open Question~3.33 has a
negative answer.
\end{proposition}

\begin{proof}
In~\cite[Section~7, pp.~31--32]{BrownLeary2025}, $K_2$ is an integrally
acyclic two-complex on the complete graph $K_9$ ($9$ vertices, $36$ edges,
girth $3$) with $28$ embedded heptagonal faces sharing at most one edge in
each boundary intersection component. While~\cite[Section~7]{BrownLeary2025}
subdivides each edge into $5$ edges to obtain a spectacular complex,
Chapter~3, Section~1.4 of Brown's thesis~\cite{BrownThesis} imposes the
stronger condition that $K$ be \emph{very-suitable}~\cite[Chapter~2,
Definition~1.8]{BrownThesis}, meaning a uniform $d$-fold subdivision of a
pre-suitable complex with $d \ge 11$ (whereas~\cite[Definition~1.1(3)]{BrownLeary2025}
adds the branch-vertex distance condition $\ge 5$ absent from~\cite[Chapter~2,
Definition~1.5]{BrownThesis}). Taking $d \ge 11$ satisfies both sets of axioms
simultaneously: $K$ is integrally acyclic with $9 + 36(d-1)$ vertices, $36d$
edges, $28$ embedded $7d$-gons, girth $g = 3d \ge 33 \ge 13$, distance at
least $d \ge 11 \ge 5$ between distinct vertices of valence $\ge 3$, polygon
perimeter $7d > 6d = 2g$, and pairwise boundary overlap components of length
at most $d < 7d/6$.

By~\cite[Section~5, pp.~24--25 and Proposition~5.2]{BrownLeary2025}, for $D = \{k^i : i \in \N\}$ with
$k \ge 2$, $B_P$ embeds into $E_P$ in~\eqref{eq:brown-leaf} and the finite
presentation two-complex of $E_P$ is aspherical, so $E_P$ is of type
$\mathrm{F}$ with $\gd E_P \le 2$. Moreover, mapping $a_1 \mapsto 1$,
$a_2 \mapsto -1$, and $a_j \mapsto 0$ ($j \ge 3$) projects $B_P$ onto $\Z$,
so $a_1$ has infinite order in $E_P$. A nontrivial element of a free group
cannot be conjugate to its $k$th power for $k\ge2$, by cyclically reduced
length. Thus $E_P$ is not free and $\gd E_P=2$.
In Brown's defining presentation~\cite[Chapter~3, Definition~1.1]{BrownThesis}
the relation already reads $t_P a_j t_P^{-1}=a_j^k$. Eliminating the leaf
copies of the boundary generators leaves these relations and the
polygon words at index $i=0$ (exponent $1$). The remaining polygon words are consequences
by conjugation, and a polygon at index $i\in I$ already occurs among
the closed paths at that index. Thus adding the simple-cycle words at
degrees $k^i$ for $i\in I$ gives precisely the same group.
Theorem~\ref{thm:kernel-and-bl-gap}(2) gives
$\cd U = 2$ and $\gd U = 3$ for every finite-index subgroup $U \le G(S)$
whenever $I \subseteq \N$ is infinite.
\end{proof}

\section{Leary groups, Bestvina--Brady groups, and subcomplexes of contractible two-complexes}\label{sec:leary}

Let $L$ be a finite connected flag simplicial complex, $A_L$ its right-angled
Artin group, and $\BB_L = \ker\chi_1$ its standard height kernel. For every
subset $S \subseteq \Z$, Leary~\cite[Theorem~9.1]{Leary2018} constructs a
$\mathrm{CAT}(0)$ (hence contractible) cubical complex $X_L^{(S)}$ equipped
with a cellular $G_L(S)$-action and a $G_L(S)$-invariant Morse height function
$f^{(S)} : X_L^{(S)} \to \R$, recovering $G_L(\Z) = \BB_L$ on the universal
cover $X_L = X_L^{(\Z)}$ of the Salvetti complex $T_L$. For nonempty
$S \subseteq \Z$, translating $S$ by an integer does not change the
isomorphism type of $G_L(S)$~\cite[Section~1 and Theorem~9.1]{Leary2018}, so
we may arrange $0 \in S$.

When $0 \in S$, Leary's presentation~\cite[Definition~1.1, Theorem~1.2(2), and
Section~14]{Leary2018} (including the simply connected case immediately
preceding~\cite[Theorem~1.2]{Leary2018}) generates $F := G_L(\{0\})$ by all
directed edges $a = (x,y)$ of $L^1$, subject to $a\bar{a} = 1$ for opposite
directed edges $\bar{a} = (y,x)$ and the two signed triangle relations
\begin{equation}\label{eq:triangle-rels}
  a b c = 1, \qquad a^{-1} b^{-1} c^{-1} = 1
\end{equation}
for every directed triangle $(a,b,c)$ of $L$ ($a = (x,y)$, $b = (y,z)$,
$c = (z,x)$). From $abc = 1$ one has $c^{-1} = ab$, and substituting into
$a^{-1}b^{-1}c^{-1} = 1$ gives $a^{-1}b^{-1}ab = 1$, so $ab = ba$ and
$c = (ab)^{-1}$. Consequently, for \emph{every} integer $n \in \Z$ (positive,
zero, or negative), $a^n b^n c^n = a^n b^n (ab)^{-n} = 1$ holds in $F$.
Fixing a base vertex $v_0 \in L^0$, the map sending a based directed edge loop
$\gamma = (a_1,\dots,a_\ell)$ in $L^1$ to $w_n(\gamma) = a_1^n \cdots a_\ell^n \in F$
cancels backtracks and kills every $2$-simplex boundary of $L$, hence defines
a group homomorphism $\theta_n : \pi_1(L,v_0) \to F$ for every $n \in \Z$, as
in Dicks--Leary~\cite[Proposition~2]{DicksLeary1999}
and~\cite[Lemma~19.1]{Leary2018}. The group $G_L(S)$ is presented by adjoining
to $F$ the relations $w_n(\gamma) = 1$ for $n \in S \setminus \{0\}$ and
$\gamma$ in any finite list $\Gamma$ of based edge loops normally generating
$\pi_1(L,v_0)$.

\begin{proposition}\label{prop:leary-obstruction}
Assume the kernel assertion of~\cite[Corollary~C]{BIKM2026}. Let $L$ be a
finite connected flag simplicial complex whose fundamental group $\pi_1(L)$ is
not locally indicable, and let $S \subseteq \Z$ be infinite. Then every
finite-index subgroup of $G_L(S)$ has geometric dimension at least three.
\end{proposition}

\begin{proof}
Translate $S$ so that $0 \in S$, and let $p : F = G_L(\{0\}) \twoheadrightarrow G_L(S)$
be the natural epimorphism with kernel $N = \ker p$. Since $F$ is finitely
presented and $\pi_1(L,v_0)$ is not locally indicable, there exist a finitely
generated subgroup $H \le \pi_1(L,v_0)$ with finite abelianization and a
nontrivial element $1 \ne h \in H$, represented by a homotopically nontrivial
based directed edge loop $\gamma_h$ in $L^1$. For every
$n \in S \setminus \{0\}$, we have $\theta_n(\pi_1(L,v_0)) \subseteq N$
by~\cite[Lemma~19.1]{Leary2018}, so $\theta_n(H)$ is a finitely generated
subgroup of $N$ with finite abelianization; by Lemma~\ref{lem:adams-union},
$\theta_n(h) \in \A(N)$ for all $n \in S \setminus \{0\}$.

If some finite-index subgroup of $G_L(S)$ had geometric dimension at most two,
Theorem~\ref{thm:finite-closure} would give a finite subset $T_0 \subseteq N$
with $\A(N) \subseteq \ncl{T_0}_F$. Because $N$ is normally generated in $F$
by $\{w_m(\gamma) : m \in S \setminus \{0\},\; \gamma \in \Gamma\}$, the
finitely many words in $T_0$ are consequences of the relators from a finite
subset $J \subset S$ containing $0$, so
$\ncl{T_0}_F \subseteq \ker(F \twoheadrightarrow G_L(J))$. Since $S$ is
infinite and $J$ is finite, we may pick $n \in S \setminus J$. Then
$\theta_n(h) \in \A(N) \subseteq \ncl{T_0}_F$ maps to $1$ in $G_L(J)$, meaning
that $w_n(\gamma_h) = 1$ holds in $G_L(J)$ for $n \notin J$, directly
contradicting~\cite[Lemma~14.4]{Leary2018}.
\end{proof}

Before stating the dimension consequences in dimension two, we verify that
when $\dim L \ge 2$, every $G_L(S)$ ($S \subseteq \Z$, empty or nonempty)
contains $\Z^2$. Since $\dim L \ge 2$, $L$ contains a $2$-simplex with
vertices $v_0,v_1,v_2$; in $A_L$ these commute and generate $\Z^3$, inside
which $v_0 v_1^{-1}$ and $v_1 v_2^{-1}$ generate $\Z^2 \le \BB_L$. If
$S \ne \varnothing$ (translated so $0 \in S$), the two successive directed
edges $a = (v_0,v_1)$ and $b = (v_1,v_2)$ commute in $G_L(S)$
by~\eqref{eq:triangle-rels} and map onto $v_0 v_1^{-1}$ and $v_1 v_2^{-1}$
under $G_L(S) \twoheadrightarrow \BB_L$, so generate $\Z^2 \le G_L(S)$. If
$S = \varnothing$, lifting the simply connected $2$-simplex to the flag
universal cover $\widetilde{L}$ gives $\Z^2 \le \BB_{\widetilde{L}} \le
\BB_{\widetilde{L}} \rtimes \pi_1(L) \cong G_L(\varnothing)$
by~\cite[Corollary~10.5]{Leary2018}. Because
$\Z^2 \cap U \cong \Z^2$ for every finite-index subgroup $U \le G_L(S)$, we
always have $\cd U \ge 2$ when $\dim L \ge 2$.

\begin{corollary}\label{cor:bb-and-leary}
Let $L$ be a finite integrally acyclic flag simplicial complex of dimension
exactly two.
\begin{enumerate}
\item Every finite-index subgroup $U \le \BB_L$ satisfies $\cd U = 2$.
Assuming the kernel assertion of~\cite[Corollary~C]{BIKM2026}, every
finite-index subgroup $U \le \BB_L$ satisfies $\gd U = 2$ if $L$ is
contractible, and $\gd U = 3$ if $L$ is not contractible.
\item Suppose in addition that $L$ is aspherical with $\pi_1(L) \ne \{1\}$
(for instance, a flag triangulation of the presentation complex of
Higman's four-generator group~\cite[Section~2]{Leary2018}). Then for every
$S \subseteq \Z$, the group $G_L(S)$ is of type $\FH$ (hence of type $\FP$),
and every finite-index subgroup $U \le G_L(S)$ satisfies $\cd U = 2$. For
$|S| \le 1$, every finite-index subgroup $U \le G_L(S)$ satisfies $\gd U = 2$
(and $G_L(\{n\})$ has type $\mathrm{F}$). Assuming the kernel assertion
of~\cite[Corollary~C]{BIKM2026}, for every infinite $S \subseteq \Z$ and every
finite-index subgroup $U \le G_L(S)$ one has $\gd U = 3$, and the infinite
subsets $S \subseteq \Z$ yield $2^{\aleph_0}$ quasi-isometry classes of such
groups.
\end{enumerate}
\end{corollary}

\begin{proof}
(1) By Bestvina and Brady~\cite[Theorem~8.6]{BestvinaBrady1997}, any
nonintegral level set $X_{L,t}$ ($t \in \R \setminus \Z$) in $X_L$ is a
two-dimensional free cocompact $\BB_L$-CW complex homotopy equivalent to a
wedge of copies of $L$, hence integrally acyclic; its cellular chain complex
gives $\cd \BB_L \le 2$, and the $\Z^2$ subgroup gives $\cd U = 2$ for every
finite-index $U \le \BB_L$. If $L$ is contractible, $X_{L,t}$ is contractible
and $X_{L,t}/U$ is a finite two-dimensional $K(U,1)$, so $\gd U = 2$
unconditionally. If $L$ is not contractible, Hurewicz and Whitehead imply
$\pi_1(L) \ne \{1\}$; since $L$ is finite and $H_1(L;\Z) = 0$, $\pi_1(L)$ is a
nontrivial finitely generated perfect group, so fails local indicability.
Proposition~\ref{prop:leary-obstruction} (with $S = \Z$) and the
Eilenberg--Ganea bound $\gd U \le \max\{3,\cd U\} = 3$~\cite{EilenbergGanea1957}
give $\gd U = 3$.

(2) When $L$ is also aspherical, its universal cover $\widetilde{L}$ is
contractible and therefore integrally acyclic as well.
By~\cite[Theorem~9.1, Corollaries~9.2--9.3, and
Proposition~10.1(2)]{Leary2018}, for every $S \subseteq \Z$ and
$t \in \R \setminus \Z$ the level set $X_t^{(S)} = (f^{(S)})^{-1}(t)$ is a
connected, integrally acyclic, two-dimensional CW complex on which $G_L(S)$
acts freely and cocompactly ($X_t^{(S)}/G_L(S) \cong X_{L,t}/\BB_L$, which is
finite). Thus $G_L(S)$ has type $\FH$, $\cd G_L(S) \le 2$, and $\cd U = 2$ for
every finite-index $U \le G_L(S)$. When $S = \varnothing$, $X_t^{(\varnothing)}$
is also simply connected by~\cite[Proposition~10.3]{Leary2018}, hence
contractible by Whitehead's theorem, giving $\gd U = 2$. When $|S| = 1$,
translate to $S = \{0\}$; by~\cite[Corollaries~9.2--9.3 and
Propositions~10.1 and~10.3]{Leary2018}, the level set $X_0^{(\{0\})}$ at
height $0$ is free, cocompact, two-dimensional, integrally acyclic, and simply
connected, hence contractible, giving a finite two-dimensional classifying
space $X_0^{(\{0\})}/U$ and $\gd U = 2$. When $S$ is infinite,
Proposition~\ref{prop:leary-obstruction} and Eilenberg--Ganea give $\gd U = 3$
under~\cite[Corollary~C]{BIKM2026}. By Kropholler, Leary, and
Soroko~\cite[Theorem~1.1]{KrophollerLearySoroko2020}, $\{G_L(S) : S \subseteq \Z\}$
contains $2^{\aleph_0}$ quasi-isometry classes; removing the countably many
finite subsets leaves $2^{\aleph_0}$ quasi-isometry classes among infinite
$S \subseteq \Z$.
\end{proof}

We next establish both directions of the geometric transfer between finite
connected flag complexes $L$ and the class $\W$ of CW subcomplexes of
(possibly infinite) contractible CW complexes of dimension at most two. Notice
that membership $L \in \W$ refers to $L$ carrying its actual simplicial CW
structure as a CW subcomplex of some contractible two-complex $E$, with no
finiteness condition on $E$.

\begin{theorem}\label{thm:w-transfer}
Let $L$ be a finite connected flag simplicial complex, and let $\W$ denote the
class of CW complexes that are CW subcomplexes of contractible CW complexes of
dimension at most two.
\begin{enumerate}
\item \textup{(Unconditional subcomplex bound.)} If $L \in \W$, then
$\gd \BB_L \le 2$.
\item \textup{(Converse homotopy domination.)} For any infinite subset
$S \subseteq \Z$, if some finite-index subgroup $U \le G_L(S)$ satisfies
$\gd U \le 2$, then $L$ is homotopy dominated by a connected CW complex
$Y_0 \in \W$ (that is, $\operatorname{id}_L \simeq \beta \circ \alpha$ for
continuous maps $L \xrightarrow{\alpha} Y_0 \xrightarrow{\beta} L$).
Consequently, assuming~\cite[Corollary~B]{BIKM2026}, $L$ is aspherical and
$\pi_1(L)$ is locally indicable.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If $|L^0| = 1$, then $\BB_L = \{1\}$ and $\gd \BB_L = 0 \le 2$; assume
$|L^0| \ge 2$. Let $E$ be a contractible CW complex of dimension at most two
containing $L$ as a CW subcomplex. We first replace $E$ relative to $L$ by a
contractible flag simplicial complex $K$ of dimension at most two containing
$L$ as a full subcomplex. Attach all $0$-cells and $1$-cells of $E \setminus L$
to $L$, subdividing each new $1$-cell by inserting two fresh interior vertices;
since $L$ is simplicial, the resulting complex $E'_1 \cong E^1 \cup L$ has a
simplicial one-skeleton containing $L$ as a subcomplex. For each $2$-cell
$e_\lambda^2$ of $E \setminus L$, its attaching map $S^1 \to E^1 \subseteq (E'_1)^1$
has compact image, so by cellular approximation and subdivision of $S^1$ it is
homotopic in $(E'_1)^1$ either to a constant map at a vertex $v_\lambda$ (any
length-two backtrack walk being nullhomotopic) or to a simplicial edge loop
$(p_0,p_1,\dots,p_{m-1})$ in $(E'_1)^1$ of length $m \ge 3$ (indices modulo
$m$). In the constant case, wedge a triangulated two-sphere $\partial\Delta^3$
at $v_\lambda$. In the loop case, take fresh private rim vertices
$q_0,\dots,q_{m-1}$ and a fresh private cone apex $q_*$, and attach the $3m$
triangles $\{p_i,p_{i+1},q_{i+1}\}$, $\{p_i,q_i,q_{i+1}\}$, and
$\{q_*,q_i,q_{i+1}\}$ ($0 \le i < m$). Because $p_i \ne p_{i+1}$ in the
simplicial graph $(E'_1)^1$, $m \ge 3$, and the vertices $q_i,q_*$ are fresh,
every attached triangle has three distinct vertices and no two distinct
simplices share the same vertex set, even when the loop revisits vertices or
edges of $(E'_1)^1$. By homotopy invariance of pushouts along the disjoint
union of boundary cofibrations $\bigsqcup_\lambda S^1 \hookrightarrow \bigsqcup_\lambda D^2$~\cite[Proposition~0.18]{Hatcher2002},
the resulting two-dimensional simplicial complex $K_0$ is homotopy equivalent
to $E$, hence contractible, and contains $L$ as a subcomplex. By Leary and
Saadeto\u{g}lu~\cite[Lemma~23]{LearySaadetoglu2011} (which requires no
finiteness of $K_0$), the relative barycentric subdivision $K := (K_0,L)'$ is
a contractible flag simplicial complex of dimension at most two containing $L$
as a full subcomplex (with $|K^0| \ge |L^0| \ge 2$).

Because $L$ is full in $K$, the homomorphism $A_L\to A_K$ induced by
inclusion has a left inverse given by deleting the other vertices. The
inclusion preserves height, hence embeds $\BB_L$ in $\BB_K$. Let $X_K$ be
the universal cover of the
Salvetti complex $T_K$ (with the CW topology) and $h : X_K \to \R$ the height
function extending $\chi_1 : A_K \to \Z$. For every finite full subcomplex
$F \subseteq K$, $A_F \hookrightarrow A_K$ is a retract, so each component of
the preimage of $T_F$ in $X_K$ is a copy of the contractible universal
cover $X_F$~\cite[Theorem~2.6]{Charney2007}. For $r\ge1$, a map $S^r\to X_K$
meets only finitely many cells and therefore lands in one such component
for a sufficiently large finite full $F$. It contracts there. As $X_K$ is
connected, Whitehead's theorem gives contractibility.

To see that the level set $X_{K,1/2} = h^{-1}(1/2)$ is contractible without
assuming local finiteness of $X_K$, triangulate each oriented $d$-cube
($0 \le d \le 3$, as $\dim K \le 2$) of $X_K$ starting at $g \in A_K$ along a
simplex $\tau$ of $K$ into $d!$ $d$-simplices indexed by strict chains
$\varnothing = \tau_0 \subsetneq \tau_1 \subsetneq \cdots \subsetneq \tau_d = \tau$,
with vertices $x_j = g \prod_{w \in \tau_j} w$ of strictly increasing integer
heights $h(x_j)=h(g)+j$. Cut these simplices along $h=1/2$, retaining all
faces of the resulting polytopes. This gives a CW subdivision with level
subcomplex of dimension at most two. In the uncut triangulation, the
lower vertices of a face with highest vertex $v$ have the form
$v\prod_{w\in\eta}w^{-1}$ for a strict chain of nonempty simplices $\eta$
of $K$. Indeed, subtract each lower vertex's subset from the
subset at $v$. Conversely any such chain occurs, by taking a cube for
its largest simplex ending at $v$, and completing the chain to a maximal
one. Different subsets give different vertices by abelianization. Thus the
downward link at $v$ is the barycentric subdivision $K'$ of $K$, and the
same holds for the upward link. Both are contractible.

Filter $X^+ := h^{-1}([1/2,\infty))$ by CW subcomplexes
$X_{K,1/2} = Z_0 \subseteq Z_1 \subseteq Z_2 \subseteq \cdots$ where $Z_n$
($n \ge 1$) adds $X^+ \cap \Delta$ for all simplices $\Delta$ meeting $X^+$
whose highest vertex has height $\le n$. For each vertex $v$ with
$h(v) = n \ge 1$ and each simplex $v * \sigma$ ($\sigma \in \operatorname{Lk}_{\downarrow}(v)$),
every ray $(1-s)v + s u$ ($u \in \sigma$, $0 \le s \le 1$) meets $Z_{n-1}$ at
parameter
\begin{equation}\label{eq:cone-ray}
  s_*(u) := \min\Bigl\{1,\; \frac{n - 1/2}{n - h(u)}\Bigr\} \in (0,1],
\end{equation}
landing in $X^+ \cap \sigma \subseteq Z_{n-1}$ when $h(u) \ge 1/2$ and in
$X_{K,1/2} = Z_0 \subseteq Z_{n-1}$ when $h(u) \le 1/2$. Because
$s_* : |\operatorname{Lk}_{\downarrow}(v)| \to (0,1]$ is continuous and
consistent on overlaps, the map $u\mapsto (1-s_*(u))v+s_*(u)u$ identifies
the link with a base $B_v$ in $Z_{n-1}$. On each closed link simplex it is a
homeomorphism onto the union of the clipped opposite face and the section
at $1/2$ in the corresponding cone simplex, omitting empty pieces. The
inverse is radial projection. These identifications and their extensions
along rays glue in the CW topology, since they agree on faces and are
continuous on each closed piece. The bases are subcomplexes of the cut
structure. Distinct vertices at height $n$ lie in no common simplex, so
the new cones intersect only in their bases. Since each $B_v$ is nonempty
and contractible, it is a strong deformation retract of
$v * B_v$~\cite[Proposition~0.16 and Corollary~0.20]{Hatcher2002}, so
$Z_{n-1}$ is a strong deformation retract of $Z_n$. Symmetrically, filtering
$X^- := h^{-1}((-\infty,1/2])$ downward by lowest-vertex heights
$0,-1,-2,\dots$ deforms finite stages of $X^-$ onto $X_{K,1/2}$. Any compact
map $(D^{r+1},S^r) \to (X_K,X_{K,1/2})$ ($r \ge 0$) lands in finitely many
stages on both sides. The retractions fix the level and glue along it.
Thus every sphere in the nonempty level bounds there, by first extending
in $X_K$ and then retracting. The level is contractible by Whitehead's
theorem. The free deck action of $\BB_L\le\BB_K$ restricts to a covering
action on the level, preserving the subdivision. The quotient is therefore
a classifying space of dimension at most two.

(2) Let $S \subseteq \Z$ be infinite and $U \le G_L(S)$ a finite-index
subgroup with $\gd U \le 2$. Let $X = X_L^{(S)}$ be Leary's contractible
cubical complex with height $f = f^{(S)}$, fix $t = 1/2 \notin \Z$, and let
$Y$ be the universal cover of a two-dimensional classifying space for $U$, so
$Y$ is a contractible free $U$-CW complex of dimension at most two.
By~\cite[Corollaries~9.2--9.3 and Proposition~10.1(1)]{Leary2018}, $X_t$ is a
connected CW complex on which $G_L(S)$, and hence its finite-index subgroup
$U$, acts freely and cocompactly. Extending skeleton by skeleton over free
$U$-cell orbits into the contractible space $Y$ yields a $U$-equivariant
continuous map $\varphi : X_t \to Y$. Finitely many compact closed cells
represent the $U$-orbits of $X_t$, so their $\varphi$-images lie in a finite
subcomplex $Z_0 \subseteq Y$, and $\varphi(X_t)$ lies in the $U$-subcomplex
$Y_1 := \bigcup_{u \in U} u \cdot Z_0$, which has finitely many $U$-orbits of
cells. Because $X_t$ is connected and nonempty, $\varphi(X_t)$ lies in one
connected component $Y_0$ of $Y_1$; for every $u \in U$ and $x \in X_t$, we
have $u \cdot \varphi(x) = \varphi(u \cdot x) \in \varphi(X_t) \subseteq Y_0$,
so $u \cdot Y_0 = Y_0$. Thus $Y_0 \subseteq Y$ is a connected free
$U$-subcomplex of $Y$ (in particular $Y_0 \in \W$) having finitely many
$U$-orbits of cells.

Extending over free $U$-cell orbits into the contractible space $X$ yields a
$U$-equivariant map $\psi : Y_0 \to X$, and extending over the free $U$-orbits
of $X_t \times [0,1]$ yields a $U$-equivariant homotopy
$H : X_t \times [0,1] \to X$ from the inclusion $\iota_t : X_t \hookrightarrow X$
to $\psi \circ \varphi$. Because $Y_0$ and $X_t \times [0,1]$ have finitely
many $U$-orbits of compact closed cells and $f : X \to \R$ is $U$-invariant,
$f(\psi(Y_0))$ and $f(H(X_t \times [0,1]))$ are bounded; pick a closed
interval $[a,b] \subset \R$ containing both sets and $t$. Since $S$ is
infinite and $X$ has vertices at every integer height~\cite[Theorem~9.1]{Leary2018},
we may pick a vertex $v \in X^0$ with $f(v) \in S \setminus [a,b]$.
By~\cite[Propositions~12.1--12.2]{Leary2018}, the shadow $S_{v,L} \subseteq X_t$
is homeomorphic to $L$ via a map $j : L \xrightarrow{\sim} S_{v,L} \hookrightarrow X_t$,
and there is a retraction $\rho : f^{-1}([a,b]) \to S_{v,L}$. Setting
$\alpha := \varphi \circ j : L \to Y_0$ and
$\beta := j^{-1} \circ \rho \circ \psi : Y_0 \to L$, the homotopy
$(x,s) \mapsto j^{-1}(\rho(H(j(x),s)))$ shows $\beta \circ \alpha \simeq \operatorname{id}_L$.

Finally, assume~\cite[Corollary~B]{BIKM2026}. Since $Y_0$ is a connected CW
subcomplex of the contractible two-complex $Y$, $Y_0$ is aspherical and
$\pi_1(Y_0,y_0)$ is locally indicable. For $x_0 \in L$ and $y_0 = \alpha(x_0)$,
the homotopy $\operatorname{id}_L \simeq \beta \circ \alpha$ implies that
$(\beta \circ \alpha)_* : \pi_m(L,x_0) \to \pi_m(L,\beta(y_0))$ is a
basepoint-change isomorphism for every $m \ge 1$, so
$\alpha_* : \pi_m(L,x_0) \to \pi_m(Y_0,y_0)$ is injective for every $m \ge 1$.
Hence $\pi_m(L,x_0) = 0$ for all $m \ge 2$ ($L$ is aspherical) and
$\pi_1(L,x_0)$ embeds into $\pi_1(Y_0,y_0)$ ($\pi_1(L)$ is locally indicable).
\end{proof}

\begin{corollary}\label{cor:h2-zero-flag}
Let $L$ be a finite connected flag simplicial complex of dimension exactly
two with $H^2(L;\Z)=0$. Every finite-index subgroup $U\le\BB_L$ satisfies
$\cd U=2$. If $\pi_1(L)$ is not locally indicable or $L$ is not aspherical,
then, assuming~\cite[Corollary~B]{BIKM2026}, every such $U$ satisfies
$\gd U=3$. Under these hypotheses, failure of asphericity already implies
failure of local indicability.
\end{corollary}

\begin{proof}
Because $L$ is a finite two-dimensional simplicial complex, its integral
cochain complex terminates at $C^1(L;\Z) \xrightarrow{\delta^1} C^2(L;\Z) \to 0$
with finitely generated free abelian groups, and $H^2(L;\Z) = 0$ means
$\delta^1$ is surjective. Right-exactness of $-\otimes_\Z A$ implies
$H^2(L;A)=0$ for every abelian group $A$, so the trivial cohomological
dimension $\tcd_\Z L=\sup\{i : H^i(L;A)\ne0\text{ for some abelian group }A\}$
is at most $1$. Since $\dim L=2$ forces $|L^0|\ge3$, Leary and
Saadeto\u{g}lu~\cite[Theorem~22]{LearySaadetoglu2011} give
$\cd \BB_L = \max\{\dim L,\, 1 + \tcd_\Z L\} = 2$, and the $\Z^2$ subgroup
from a triangle of $L$ gives $\cd U = 2$ for every finite-index $U \le \BB_L$.
Under~\cite[Corollary~B]{BIKM2026}, Theorem~\ref{thm:w-transfer}(2)
excludes $\gd U\le2$ under either alternative, so Eilenberg--Ganea gives
$\gd U=3$. For the last claim, $H^2(L;\Q)=0$ implies $H_2(L;\Q)=0$.
If $\pi_1(L)$ is locally indicable, it belongs to the class of groups
conservative over $\Q$ by Howie and Schneebeli~\cite[pp.~71--72,
Theorem~2(iii)]{HowieSchneebeli1983}. Apply the defining covering property
to the universal cover to get $H_2(\widetilde L;\Q)=0$. Its integral
second homology is torsion-free as a subgroup of cellular two-chains,
hence zero. The simply connected acyclic cover is contractible.
\end{proof}

\section{Arbitrary integral characters of right-angled Artin groups and undecidability}\label{sec:weights}

We now prove Theorem~\ref{thm:artin-weights-intro}, beginning with the
comparison between arbitrary full-support integral characters and the standard
height character $\chi_1$.

\begin{lemma}\label{lem:power-embedding}
Let $L$ be a finite flag simplicial complex and let $(m_v)_{v \in L^0}$ be any
tuple of nonzero integers. The assignment $v \mapsto v^{m_v}$ ($v \in L^0$)
extends to an injective group homomorphism $\phi : A_L \hookrightarrow A_L$.
In particular, if $\chi : A_L \to \Z$ satisfies $\chi(v) \ne 0$ for every
$v \in L^0$, then $U = \ker\chi$ and $\BB_L = \ker\chi_1$ each embed as a
subgroup of the other, so $\cd U = \cd \BB_L$ and $\gd U = \gd \BB_L$.
\end{lemma}

\begin{proof}
For $L = \varnothing$ we have $A_\varnothing = \BB_\varnothing = U = \{1\}$
and both assertions are immediate; assume $L \ne \varnothing$. If $\{u,v\}$ is
an edge of $L$, then $u$ and $v$ commute in $A_L$, so $u^{m_u}$ and $v^{m_v}$
commute in $A_L$ and $\phi : A_L \to A_L$ is a well-defined homomorphism.
Viewing $A_L$ as the graph product of infinite cyclic vertex groups
$\langle v \rangle$, Green's normal form theorem~\cite[Theorem~3.9]{Green1990}
represents every nontrivial element $1 \ne x \in A_L$ by a nonempty
syllable sequence $(v_1^{k_1},\dots,v_r^{k_r})$ ($r \ge 1$, $v_i \in L^0$,
$k_i \in \Z \setminus \{0\}$) that is graph-reduced, meaning that no two equal
vertices $v_i = v_j$ ($i < j$) commute with all intervening vertices
$v_{i+1},\dots,v_{j-1}$, and guarantees that no nonempty graph-reduced
sequence represents $1 \in A_L$. Under $\phi$, this sequence maps to
$(v_1^{m_{v_1} k_1},\dots,v_r^{m_{v_r} k_r})$, which has the identical vertex
sequence $(v_1,\dots,v_r)$ and nonzero exponents $m_{v_i} k_i \in \Z \setminus \{0\}$,
hence remains nonempty and graph-reduced. Thus $\phi(x) \ne 1$, proving
injectivity.

Now assume $\chi(v) \ne 0$ for all $v \in L^0$. Taking $m_v = \chi(v)$ defines
an injection $\phi_1 : A_L \hookrightarrow A_L$ satisfying
$\chi_1(\phi_1(v)) = \chi(v) \cdot 1 = \chi(v)$ on every generator and hence
$\chi_1 \circ \phi_1 = \chi$ on $A_L$, so $\phi_1$ embeds $U = \ker\chi$ into
$\BB_L = \ker\chi_1$. Conversely, choose a positive common multiple $d \ge 1$
of $\{|\chi(v)| : v \in L^0\}$ and set $m'_v = d/\chi(v) \in \Z \setminus \{0\}$;
the resulting injection $\phi_2 : A_L \hookrightarrow A_L$ satisfies
$\chi(\phi_2(v)) = (d/\chi(v))\chi(v) = d\,\chi_1(v)$ on generators and hence
$\chi \circ \phi_2 = d\,\chi_1$, embedding $\BB_L$ into $U$. Monotonicity of
$\cd$ and $\gd$ on subgroups yields $\cd U = \cd \BB_L$ and $\gd U = \gd \BB_L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:artin-weights-intro}]
All groups occurring below are subgroups of $A_L$, hence have finite
geometric and cohomological dimensions bounded by $\dim T_L = \dim L + 1$
(with $\dim\varnothing = -1$). Because $M \subseteq L$ is a full subcomplex on
the nonzero-weight vertices, $A_M \hookrightarrow A_L$ is split by vertex
deletion and $U_M := U \cap A_M = \ker(\chi|_M)$ embeds into $U$; by
Lemma~\ref{lem:power-embedding}, $\BB_M$ and $U_M$ embed into one another.

For each zero-weight clique $\sigma \subseteq L^0 \setminus M^0$, the join
$\sigma * M_\sigma$ is a full subcomplex of $L$ in which every vertex of
$\sigma$ commutes with every vertex of $\sigma \cup M_\sigma^0$. Hence
$A_{\sigma * M_\sigma} \cong \Z^{|\sigma|} \times A_{M_\sigma} \le A_L$, and
since $\chi|_{\sigma} = 0$, intersecting with $U = \ker\chi$ embeds
$\Z^{|\sigma|} \times U_{M_\sigma}$---and therefore, by
Lemma~\ref{lem:power-embedding} applied to $M_\sigma$,
$\Z^{|\sigma|} \times \BB_{M_\sigma}$---as a subgroup of $U$. Note that for
any group $B$ of finite cohomological dimension $n = \cd B < \infty$, one has
$\cd(\Z \times B) = n + 1$: tensoring a length-$n$ projective $\Z B$-resolution
of $\Z$ with the length-$1$ free $\Z[\Z]$-resolution of $\Z$ gives
$\cd(\Z \times B) \le n + 1$, while choosing a $\Z B$-module $V$ with
$H^n(B;V) \ne 0$ and giving $V$ the trivial $\Z$-action makes the
$\Z$-cochain differential vanish, so the K\"unneth / Lyndon--Hochschild--Serre
spectral sequence gives $H^{n+1}(\Z \times B;V) \cong H^n(B;V) \ne 0$.
Induction on $|\sigma|$ yields
$\cd(\Z^{|\sigma|} \times \BB_{M_\sigma}) = |\sigma| + \cd \BB_{M_\sigma}$,
establishing the lower bound
\[
  \cd U \ge \max_\sigma \bigl(|\sigma| + \cd \BB_{M_\sigma}\bigr).
\]

We prove the matching upper bound for $\cd U$ by induction on the number
$z = |L^0 \setminus M^0|$ of zero-weight vertices. When $z = 0$, $L = M$, only
$\sigma = \varnothing$ occurs, and Lemma~\ref{lem:power-embedding} gives
$\cd U = \cd \BB_M$. Suppose $z \ge 1$ and pick $v \in L^0 \setminus M^0$. Let
$L' = L \setminus \{v\}$ and $K_v = \lk_L(v)$ be the full subcomplexes on
$L^0 \setminus \{v\}$ and on the neighbours of $v$ in $L$, respectively. Since
the only defining relations of $A_L$ involving $v$ commute $v$ with $K_v^0$
and $A_{K_v} \le A_{L'}$, $A_L$ is the HNN extension
\[
  A_L \cong \bigl\langle A_{L'}, v \;\big|\; v x v^{-1} = x\ (\forall x \in A_{K_v})\bigr\rangle.
\]
Thus $A_L$ acts without edge inversions on the directed Bass--Serre tree
$\mathcal{T}$~\cite[Chapter~I, Section~5]{Serre1980}, with vertex stabilizers
conjugate to $A_{L'}$ and edge stabilizers conjugate to $A_{K_v}$. Restricting
to the normal subgroup $U \trianglelefteq A_L$, $U$ acts on $\mathcal{T}$
without inversions, with vertex stabilizers isomorphic to
$U_{L'} := U \cap A_{L'} = \ker(\chi|_{L'})$ and edge stabilizers isomorphic
to $U_{K_v} := U \cap A_{K_v} = \ker(\chi|_{K_v})$. From the short exact
cellular chain sequence $0 \to C_1(\mathcal{T}) \to C_0(\mathcal{T}) \to \Z \to 0$
of left $\Z U$-modules (whose terms are direct sums of induced modules
$\Z[U/U_e]$ and $\Z[U/U_x]$) we obtain the following bound. Inducing
projective resolutions from the stabilizers and taking direct sums bounds
the projective dimensions of $C_0$ and $C_1$ by those of the respective
stabilizers. The long exact Ext sequence then gives
\[
  \cd U \le \max\{\cd U_{L'},\, 1 + \cd U_{K_v}\}.
\]
By the induction hypothesis on $L'$ (which has $z - 1$ zero-weight vertices
and nonzero-weight subcomplex $M$), $\cd U_{L'}$ equals the maximum over
zero-weight cliques $\sigma$ in $L$ with $v \notin \sigma$. In $K_v$, the
nonzero-weight subcomplex is $M^{(v)} = K_v \cap M$, and the zero-weight
cliques $\tau$ of $K_v$ correspond bijectively to the zero-weight cliques
$\sigma = \tau \cup \{v\}$ of $L$ containing $v$, with
$|\sigma| = |\tau| + 1$ and $(M^{(v)})_\tau = M_{\tau \cup \{v\}} = M_\sigma$.
Hence $1 + \cd U_{K_v}$ equals the maximum over zero-weight cliques $\sigma$
containing $v$, completing the induction for $\cd U$.

We now prove $\gd U = \max\{\cd U, \gd \BB_M\}$. Since $\BB_M$ embeds into
$U_M \le U$, we always have $\max\{\cd U, \gd \BB_M\} \le \gd U$. If
$\cd U = 0$, then $U = \{1\}$ (as $U \le A_L$ is torsion-free), so
$\BB_M = \{1\}$ and $\gd U = 0$. If $\cd U = 1$, Stallings--Swan~\cite{Stallings1968,Swan1969}
makes $U$ free, so $\gd U = 1 \ge \gd \BB_M$. If $\cd U \ge 3$,
Eilenberg--Ganea~\cite{EilenbergGanea1957} gives $\gd U = \cd U \ge \gd \BB_M$.
There remains the case $\cd U = 2$, where Eilenberg--Ganea gives
$\gd U \in \{2,3\}$ and $\gd \BB_M \le \gd U \le 3$. If $\gd \BB_M = 3$, then
$3 = \gd \BB_M \le \gd U \le 3$, so $\gd U = 3 = \max\{\cd U, \gd \BB_M\}$.
Suppose instead that $\cd U = 2$ and $\gd \BB_M \le 2$; we show $\gd U \le 2$
by induction on $z = |L^0 \setminus M^0|$. For $z = 0$,
Lemma~\ref{lem:power-embedding} gives $\gd U = \gd \BB_M \le 2$. For $z \ge 1$,
decompose along $v \in L^0 \setminus M^0$ as above: $L'$ still has
nonzero-weight subcomplex $M$ with $\gd \BB_M \le 2$ and $\cd U_{L'} \le \cd U = 2$,
so $\gd U_{L'} \le 2$ (by induction when $\cd U_{L'} = 2$, and by the cases
already settled when $\cd U_{L'} \le 1$); meanwhile the $\cd$ formula gives
$1 + \cd U_{K_v} \le \cd U = 2$, so $\cd U_{K_v} \le 1$ and hence
$\gd U_{K_v} \le 1$ by Stallings--Swan. Gluing classifying spaces of
dimensions $\le 2$ for vertex groups along double mapping cylinders of
classifying spaces of dimensions $\le 1$ for edge groups over the quotient
graph of groups $U \backslash \mathcal{T}$ builds a connected CW complex of
dimension at most two with fundamental group $U$ whose universal cover is a
tree of contractible spaces over $\mathcal{T}$~\cite[Proposition~3.6, pp.~156--157]{ScottWall1979}.
Over a finite subtree the space is contractible by successively removing
leaves, since each added double mapping cylinder forms a homotopy pushout
of contractible spaces. Every sphere meets only finitely many cells and
thus lies over a finite subtree. Whitehead's theorem gives contractibility
of the whole cover and $\gd U\le2$, proving~\eqref{eq:weighted-dimensions}.

Finally, $\cd U$ is effectively computable from $(L,\chi)$: for any finite
flag complex $J$, $\cd \BB_J = 0$ if $|J^0| \le 1$, and for $|J^0| \ge 2$
Leary and Saadeto\u{g}lu~\cite[Theorem~22]{LearySaadetoglu2011} give
$\cd \BB_J = \max\{\dim J,\, 1 + \tcd_\Z J\}$, where $\tcd_\Z J$ is computed
from the finitely generated integral homology groups by the universal
coefficient theorem. Indeed, $H^i(J;A)=0$ for all abelian groups $A$ if and
only if $H_i(J;\Z)=0$ and $H_{i-1}(J;\Z)$ is torsion-free, with
$H_{-1}=0$. For $J$ nonempty, degree zero always contributes.
\end{proof}

We close by separating the two late-2026 algorithmic and topological inputs
in the resulting decision problems.

\begin{corollary}\label{cor:undecidable-flag}
\begin{enumerate}
\item Assume the kernel assertion of~\cite[Corollary~C]{BIKM2026} and
\cite[Theorem~B]{MacManusVankov2026}. There is no algorithm that takes a
finite integrally acyclic flag simplicial complex $L$ of dimension two and
decides whether $\gd \BB_L = 2$ (equivalently, whether $\gd \BB_L = 3$), even
though the word problem on the directed-edge generators of $\BB_L$ is
uniformly decidable from $L$.
\item Assume only~\cite[Theorem~B]{MacManusVankov2026} (without assuming
\cite{BIKM2026}). There is no algorithm that takes a finite group presentation
of $F$ and decides whether its maximal locally indicable quotient $F/\A(F)$ is
finitely presented, even under the promise that $F/\A(F)$ has type $\FH$, type
$\FL$, and $\cd(F/\A(F)) = 2$.
\end{enumerate}
\end{corollary}

\begin{proof}
Let $\mathcal{P}$ be the effectively enumerable Adian--Rabin family of balanced
two-generator, two-relator presentations $P = \langle x,y \mid r_1,r_2 \rangle$
given by~\cite[Theorem~B]{MacManusVankov2026} (compare~\cite[proof of
Corollary~C]{MacManusVankov2026}), for which triviality of the presented group
is undecidable. Given $P \in \mathcal{P}$, compute the $2 \times 2$
abelianization exponent matrix $E(P) \in M_2(\Z)$: if $|\det E(P)| \ne 1$, $P$
is nontrivial and we effectively replace $P$ by the fixed balanced unimodular
presentation $P_{\mathrm{nt}} = \langle x,y \mid x^2 y^{-5},\; x^2(xy^{-1})^{-3} \rangle$
with determinant $2\cdot 3-5=1$. It maps onto $A_5$ via
$x\mapsto (0\;1)(2\;3)$ and $y\mapsto (0\;1\;2\;3\;4)$, composing
right to left. Indeed $xy^{-1}$ has order three and the image contains
elements of orders two, three and five, hence has order divisible by $30$.
The simple group $A_5$ has no index-two subgroup. Thus we obtain uniformly
a balanced presentation $P' = \langle x,y \mid r'_1,r'_2 \rangle$
with $|\det E(P')| = 1$ presenting $\{1\}$ if and only if $P$ does. Note that
neither $r'_1$ nor $r'_2$ is the empty word, since $|\det E(P')| = 1$ forbids a
zero row. Model $S^1 \vee S^1$ simplicially by two $3$-cycles wedged at a
single vertex $v_0$; each $r'_j$ traces a simplicial edge loop of length
$m_j = 3|r'_j| \ge 3$, along which we attach the triangulated cone-cylinder of
$3m_j$ triangles from the proof of Theorem~\ref{thm:w-transfer}(1) and take
the barycentric subdivision to form a finite flag simplicial complex $L = L(P)$
of dimension two. Homotopy equivalence with the presentation two-complex of
$P'$ gives $\pi_1(L) \cong \langle x,y \mid r'_1,r'_2 \rangle$,
$H_1(L;\Z) = 0$ (by $|\det E(P')| = 1$), and $H_2(L;\Z) = 0$ (by
$\chi(L) = 1 - 2 + 2 = 1$ and $\dim L = 2$). Hence $L$ is integrally acyclic,
and $L$ is contractible if and only if $\pi_1(L) = \{1\}$.

For~(1), Corollary~\ref{cor:bb-and-leary}(1) gives $\gd \BB_L = 2$ when $P$ is
trivial and $\gd \BB_L = 3$ otherwise; the directed-edge generators $(u,v)$ of
$\BB_L$ map explicitly to $u v^{-1} \in A_L$, where Green's normal form solves
the word problem uniformly.

For~(2), compute from $L$ the finite edge-and-triangle presentation of
$F := G_L(\{0\})$. The kernel $N = \ker(F \twoheadrightarrow \BB_L)$ is
normally generated in $F$ by $\bigcup_{n \in \Z \setminus \{0\}} \theta_n(\pi_1(L))$;
since $\pi_1(L)$ is finitely generated and perfect, Lemma~\ref{lem:adams-union}
places every $\theta_n(\pi_1(L))$---and hence $N$---inside $\A(F)$.
Conversely, we check that every right-angled Artin group $A_L$ (and hence its
subgroup $\BB_L$) is locally indicable by induction on $|L^0|$: deleting a
vertex $v \in L^0$ defines a retraction $r_v : A_L \twoheadrightarrow A_{L \setminus \{v\}}$
sending $v \mapsto 1$, whose kernel intersects every conjugate of
$A_{L \setminus \{v\}}$ trivially, hence acts freely on the HNN Bass--Serre
tree of $A_L = A_{L \setminus \{v\}} *_{A_{\lk(v)}}$ and is therefore free~\cite[Chapter~I,
Section~3.3, Theorem~4]{Serre1980}; an extension of locally indicable groups
is locally indicable, completing the induction. Since $\BB_L$ is locally
indicable, $\A(F) \subseteq N$, so $F/\A(F) \cong \BB_L$ unconditionally. By
Bestvina--Brady~\cite[Theorem~8.6]{BestvinaBrady1997}, the unbranched level
set $X_{L,1/2}$ is a free cocompact two-dimensional $\BB_L$-CW complex
homotopy equivalent to a wedge of copies of $L$ itself, hence integrally
acyclic (without requiring $L$ to be aspherical); its cellular chains give a
length-two finite free $\Z[\BB_L]$-resolution of $\Z$, so $F/\A(F) \cong \BB_L$
always has type $\FH$, type $\FL$, and $\cd = 2$. By~\cite[Main
Theorem]{BestvinaBrady1997}, $\BB_L$ is finitely presented if and only if $L$
is simply connected, that is, if and only if $P$ presents $\{1\}$.
\end{proof}

\begin{proposition}\label{prop:recursive-gd}
Assume only the kernel assertion of~\cite[Corollary~C]{BIKM2026} (without
assuming~\cite{MacManusVankov2026}). Fix a finite flag triangulation
$L_H$ of the aspherical, integrally acyclic presentation two-complex of
Higman's four-generator perfect group~\cite{Higman1951}, \cite[Section~2]{Leary2018}.
For each Turing machine index $e \in \N$, set
\[
  S_e := \{0\} \cup \{n \in \Z : n \ge 1 \text{ and machine } e \text{ halts within } n \text{ steps}\}.
\]
Then the presentations $P_{L_H}(\Gamma,S_e)$, including the prescribed
loop relations, form a
uniformly computable sequence of recursive presentations on a fixed finite
generating tuple such that every presented group $G_e = G_{L_H}(S_e)$ has type
$\FH$ and $\cd G_e = 2$, while $\gd G_e = 3$ (and every finite-index subgroup
of $G_e$ has $\gd = 3$) if machine $e$ halts, and $\gd G_e = 2$ (with $G_e$ of
type $\mathrm{F}$) if machine $e$ does not halt.
\end{proposition}

\begin{proof}
Membership of $n\ge1$ in $S_e$ is decidable by simulating machine $e$ for
$n$ steps. Output the edge and triangle relations once and the words
$w_n(\gamma)$ for $\gamma\in\Gamma$ at each positive $n\in S_e$. This is
a uniform enumeration. One may use raw relator strings and nonempty
loop words, so a proposed long word of length $m$ needs only $n\le m$.
A nonhalting machine gives $S_e=\{0\}$, and a halting machine gives an
infinite set, including when it halts immediately.

For completeness, write the four Higman relations as
$a^b=a^2$, $b^c=b^2$, $c^d=c^2$, $d^a=d^2$ with $x^y=y^{-1}xy$.
Each two-generator piece is the aspherical mapping torus of a degree-two
circle map, with both generators of infinite order. Indeed its cyclic
cover is a two-sided mapping telescope with fundamental group
$\Z[1/2]$ and no higher homotopy, by exhaustion by finite telescopes.
Glue the first pair along the $b$-circle and the second pair along the
$d$-circle. In each amalgam $a,c$ freely generate by the reduced word
theorem, since no nonzero power of either belongs to the common cyclic
subgroup (use the stable-letter exponent in each piece). Glue the two
halves along the rose on $a,c$. At both stages the edge groups inject,
so the tree-of-spaces argument above gives asphericity and preserves
the embedded vertex groups. The four exponent rows are signed coordinate
vectors up to permutation, so the presentation complex is acyclic.
Thus $L_H$ satisfies all hypotheses of
Corollary~\ref{cor:bb-and-leary}(2), which yields all
asserted properties.
\end{proof}

\section{Verification, reproducibility, and open boundaries}\label{sec:checks}

All infinite-group and topological theorems in Sections~\ref{sec:marked}--\ref{sec:weights}
depend on the mathematical proofs written above together with the cited
results in the literature; no theorem relies on an external calculation. To
test edge cases, parameter thresholds, and potential counterexamples, two
standalone Python~3 scripts using only the standard library check four finite
control suites:
\begin{enumerate}
\item \emph{Brown--Leary heptagonal complex and terminal-projection control
(Proposition~\ref{prop:brown-question} and Lemma~\ref{lem:bp-membership}).}
Generating the degree-$9$ projective action of $\mathrm{PGL}_2(\mathbb{F}_8)$
on $\mathbb{P}^1(\mathbb{F}_8)$ ($\mathbb{F}_8 = \mathbb{F}_2[a]/(a^3 + a + 1)$)
recovers all $9\cdot8\cdot7=504$ elements. The orbit of the multiplication-by-$a$
cycle on $\mathbb{F}_8^\times$ consists of $36$ unoriented heptagons.
Their consecutive triples, read both ways, cover the $504$ ordered triples
of distinct vertices of $K_9$ exactly once. Thus each connected overlap
contains at most one edge. We retain the $28$ heptagons passing through
$\infty$, whose incidence matrix in the fundamental cycle basis of the star at
$\infty$ has exact fraction-free integral determinant $\pm 1$ (confirming
$H_1(K_2;\Z) = H_2(K_2;\Z) = 0$, while replacing one row by another gives
determinant $0$). Counting after subdivision gives
$\chi = V - E + 28 = 1$ for every $d$, failure of girth $3d \ge 13$ at
$d = 4$, and satisfaction of all spectacularity conditions of~\cite[Definition~1.1]{BrownLeary2025}
from $d = 5$ ($153$ vertices, $180$ edges, girth $15$, perimeter $35$) onward,
and simultaneous satisfaction of thesis very-suitability~\cite[Chapter~2,
Definition~1.8]{BrownThesis} from $d = 11$ ($369$ vertices, $396$ edges, girth
$33$, perimeter $77$) onward. The script samples $d=4,5,11$. On $C_3 \times C_2 \twoheadrightarrow C_3$ with
embedded edge subgroup $C_3 \times \{0\}$, projecting to the terminal quotient
isolates a unique candidate in $C_3$ on all $6$ elements while omitting the
upstairs equality test $u v^{-1} = 1$ of Lemma~\ref{lem:bp-membership} yields
false positives on $3$ of $6$ elements.
\item \emph{Signed triangle power relations in Leary presentations
(equation~\eqref{eq:triangle-rels}).} Across all $36$ ordered pairs $(a,b)$ in
the nonabelian group $S_3$ with $c = (ab)^{-1}$, imposing both $abc = 1$ and
$a^{-1}b^{-1}c^{-1} = 1$ forces $ab = ba$ and $a^n b^n c^n = 1$ across all
$234$ combinations of the $18$ commuting pairs and exponents $-6 \le n \le 6$, whereas omitting the
reverse relation $a^{-1}b^{-1}c^{-1} = 1$ fails $a^2 b^2 c^2 = 1$ on $18$
noncommuting pairs.
\item \emph{Weighted character dimensions on complete graphs
(Theorem~\ref{thm:artin-weights-intro}).} Across all
$\sum_{n=0}^6 4^n = 5{,}461$ weight assignments $\chi : L^0 \to \{-3,0,1,2\}$
on complete graphs $K_n$ ($0 \le n \le 6$, where $A_{K_n} = \Z^n$ and
$\ker\chi \cong \Z^n$ if $\chi = 0$ and $\Z^{n-1}$ otherwise), the formula
$\max_\sigma(|\sigma| + \cd \BB_{M_\sigma})$ agrees in every case with the
exact rank of $\ker\chi$, including $\chi = 0$ and single-live-vertex boundary
cases where $\BB_{\{v\}} = \{1\}$.
\filbreak
\item \emph{Unimodular balanced presentations versus nontrivial perfect
quotients (Corollary~\ref{cor:undecidable-flag}).} The exponent matrices give
$|\det E|=1$ on three trivial-group controls and on the presentation
$\langle x,y\mid x^3y^{-5},\;x^3(y^{-1}x^{-1})^2\rangle$.
For the latter the rows are $(3,-5)$ and $(1,-2)$.
The permutations $x=(0\;1\;2)$ and $y=(0\;2\;4\;1\;3)$ satisfy both
relations. Closing this pair under multiplication gives all $60$ elements
of $A_5$, as for the distinct pair used for $P_{\mathrm{nt}}$ in
Corollary~\ref{cor:undecidable-flag}. Thus unimodularity alone does not
imply triviality.
\end{enumerate}

These finite tests have no role in proving the general conclusions. The
arguments leave open here a general classification for finite nonempty
$S$ in the Brown--Leary family with two-dimensional leaves, or finite
$|S|\ge2$ in the aspherical acyclic Leary examples of
Corollary~\ref{cor:bb-and-leary}(2). They do not determine whether a
finitely presented group can satisfy $\cd=2$ and $\gd=3$, nor give a
general decision procedure for $\gd\BB_L$ in the aspherical, locally
indicable case with $\dim L=2$ and $H^2(L;\Z)=0$.

\bibliographystyle{amsplain}
\bibliography{references}

@article{Adams1955,
  author = {Adams, J. F.},
  title = {A new proof of a theorem of {W. H. Cockcroft}},
  journal = {Journal of the London Mathematical Society},
  volume = {30},
  number = {4},
  pages = {482--488},
  year = {1955},
  note = {\href{https://doi.org/10.1112/jlms/s1-30.4.482}{doi:\nolinkurl{10.1112/jlms/s1-30.4.482}}}
}

@article{BarquineroRuffoniYe2021,
  author = {Barquinero, Danielle and Ruffoni, Lorenzo and Ye, Kaidi},
  title = {Graphical splittings of {Artin} kernels},
  journal = {Journal of Group Theory},
  volume = {24},
  number = {4},
  pages = {711--735},
  year = {2021},
  note = {\href{https://doi.org/10.1515/jgth-2020-0124}{doi:\nolinkurl{10.1515/jgth-2020-0124}}; \href{https://arxiv.org/abs/2004.13206v4}{arXiv:2004.13206v4}}
}

@misc{BIKM2026,
  author = {Bartholdi, Laurent and Ionin, Vasily and Kuzminskiy, Artem and Mikhailov, Roman},
  title = {On the {Whitehead} asphericity conjecture},
  howpublished = {Preprint, \href{https://arxiv.org/abs/2612.22493v1}{arXiv:2612.22493v1}},
  month = {14 December},
  year = {2026}
}

@article{BestvinaBrady1997,
  author = {Bestvina, Mladen and Brady, Noel},
  title = {Morse theory and finiteness properties of groups},
  journal = {Inventiones Mathematicae},
  volume = {129},
  number = {3},
  pages = {445--470},
  year = {1997},
  note = {\href{https://doi.org/10.1007/s002220050168}{doi:\nolinkurl{10.1007/s002220050168}}}
}

@book{Bieri1981,
  author = {Bieri, Robert},
  title = {Homological dimension of discrete groups},
  edition = {Second},
  series = {Queen Mary College Mathematics Notes},
  publisher = {Queen Mary College, Department of Pure Mathematics},
  address = {London},
  year = {1981}
}

@book{KSBrown1982,
  author = {Brown, Kenneth S.},
  title = {Cohomology of groups},
  series = {Graduate Texts in Mathematics},
  volume = {87},
  publisher = {Springer-Verlag},
  address = {New York},
  year = {1982},
  note = {\href{https://doi.org/10.1007/978-1-4684-9327-6}{doi:\nolinkurl{10.1007/978-1-4684-9327-6}}}
}

@phdthesis{BrownThesis,
  author = {Brown, Thomas M.},
  title = {Uncountably many quasi-isometry classes of groups of type {$\mathrm{FP}$} via graphical small cancellation theory},
  school = {University of Southampton},
  year = {2022},
  note = {submitted copy dated August 2021 (\href{https://thomasmbrown.github.io/static/pdf/thesis_phd.pdf}{author-hosted PDF}); repository record dated January 2022, deposited 12 May 2022 (\href{https://eprints.soton.ac.uk/456817/}{Southampton ePrints 456817})}
}

@article{BrownLeary2025,
  author = {Brown, Thomas M. and Leary, Ian J.},
  title = {Groups of type {$\mathrm{FP}$} via graphical small cancellation},
  journal = {Groups, Geometry, and Dynamics},
  volume = {19},
  number = {1},
  pages = {1--35},
  year = {2025},
  note = {published online 2024; \href{https://doi.org/10.4171/GGD/796}{doi:\nolinkurl{10.4171/GGD/796}}; \href{https://arxiv.org/abs/2004.04550}{arXiv:2004.04550}}
}

@article{Charney2007,
  author = {Charney, Ruth},
  title = {An introduction to right-angled {Artin} groups},
  journal = {Geometriae Dedicata},
  volume = {125},
  number = {1},
  pages = {141--158},
  year = {2007},
  note = {\href{https://doi.org/10.1007/s10711-007-9148-6}{doi:\nolinkurl{10.1007/s10711-007-9148-6}}; \href{https://arxiv.org/abs/math/0610668}{arXiv:math/0610668}}
}

@article{DicksLeary1999,
  author = {Dicks, Warren and Leary, Ian J.},
  title = {Presentations for subgroups of {Artin} groups},
  journal = {Proceedings of the American Mathematical Society},
  volume = {127},
  number = {2},
  pages = {343--348},
  year = {1999},
  note = {\href{https://doi.org/10.1090/S0002-9939-99-04873-X}{doi:\nolinkurl{10.1090/S0002-9939-99-04873-X}}; \href{https://arxiv.org/abs/1210.6585}{arXiv:1210.6585}}
}

@article{EilenbergGanea1957,
  author = {Eilenberg, Samuel and Ganea, Tudor},
  title = {On the {Lusternik--Schnirelmann} category of abstract groups},
  journal = {Annals of Mathematics. Second Series},
  volume = {65},
  number = {3},
  pages = {517--518},
  year = {1957},
  note = {\href{https://doi.org/10.2307/1970062}{doi:\nolinkurl{10.2307/1970062}}}
}

@phdthesis{Green1990,
  author = {Green, Elisabeth Ruth},
  title = {Graph products of groups},
  school = {University of Leeds},
  year = {1990},
  note = {\href{https://etheses.whiterose.ac.uk/id/eprint/236/}{White Rose eTheses 236}}
}

@misc{Grenfell2026,
  author = {Grenfell, Mack},
  title = {Two-generator examples and quartic filling for {OpenAI}'s counterexample to the {Eilenberg--Ganea} conjecture},
  howpublished = {Preprint, \href{https://hexagonmath.org/abs/2612.10829v1}{Hexagon 2612.10829v1}},
  month = {28 December},
  year = {2026}
}

@article{Grigorchuk1984,
  author = {Grigorchuk, R. I.},
  title = {Degrees of growth of finitely generated groups and the theory of invariant means},
  journal = {Izvestiya Akademii Nauk SSSR. Seriya Matematicheskaya},
  volume = {48},
  number = {5},
  pages = {939--985},
  year = {1984},
  note = {English transl. in \emph{Math. USSR-Izv.} \textbf{25} (1985), no.~2, 259--300}
}

@book{Hatcher2002,
  author = {Hatcher, Allen},
  title = {Algebraic topology},
  publisher = {Cambridge University Press},
  address = {Cambridge},
  year = {2002}
}

@article{Higman1951,
  author = {Higman, Graham},
  title = {A finitely generated infinite simple group},
  journal = {Journal of the London Mathematical Society},
  volume = {26},
  number = {1},
  pages = {61--64},
  year = {1951},
  note = {\href{https://doi.org/10.1112/jlms/s1-26.1.61}{doi:\nolinkurl{10.1112/jlms/s1-26.1.61}}}
}

@article{Howie1999,
  author = {Howie, James},
  title = {{Bestvina--Brady} groups and the plus construction},
  journal = {Mathematical Proceedings of the Cambridge Philosophical Society},
  volume = {127},
  number = {3},
  pages = {487--493},
  year = {1999},
  note = {\href{https://doi.org/10.1017/S0305004199003928}{doi:\nolinkurl{10.1017/S0305004199003928}}}
}

@article{HowieSchneebeli1983,
  author = {Howie, James and Schneebeli, Hans Rudolf},
  title = {Homological and topological properties of locally indicable groups},
  journal = {Manuscripta Mathematica},
  volume = {44},
  number = {1--3},
  pages = {71--93},
  year = {1983}
}

@misc{Ivanov2026,
  author = {Ivanov, S. V.},
  title = {Three-manifold groups, perfect kernels and {Whitehead}'s asphericity question},
  howpublished = {Preprint, \href{https://arxiv.org/abs/2612.00596v1}{arXiv:2612.00596v1}},
  month = {1 December},
  year = {2026}
}

@article{KrophollerLearySoroko2020,
  author = {Kropholler, Robert P. and Leary, Ian J. and Soroko, Ignat},
  title = {Uncountably many quasi-isometry classes of groups of type {$\mathrm{FP}$}},
  journal = {American Journal of Mathematics},
  volume = {142},
  number = {6},
  pages = {1931--1944},
  year = {2020},
  note = {\href{https://arxiv.org/abs/1712.05826v2}{arXiv:1712.05826v2}}
}

@article{Leary2018,
  author = {Leary, Ian J.},
  title = {Uncountably many groups of type {$\mathrm{FP}$}},
  journal = {Proceedings of the London Mathematical Society. Third Series},
  volume = {117},
  number = {2},
  pages = {246--276},
  year = {2018},
  note = {\href{https://doi.org/10.1112/plms.12135}{doi:\nolinkurl{10.1112/plms.12135}}; statement numbering follows \href{https://arxiv.org/abs/1512.06609v4}{arXiv:1512.06609v4}}
}

@misc{LearyPetrosyan2026,
  author = {Leary, Ian J. and Petrosyan, Nansen},
  title = {Universal structure of graph product kernels},
  howpublished = {Preprint, \href{https://arxiv.org/abs/2605.07853v1}{arXiv:2605.07853v1}},
  month = {8 May},
  year = {2026}
}

@article{LearySaadetoglu2011,
  author = {Leary, Ian J. and Saadeto{\u{g}}lu, M{\"u}ge},
  title = {The cohomology of {Bestvina--Brady} groups},
  journal = {Groups, Geometry, and Dynamics},
  volume = {5},
  number = {1},
  pages = {121--138},
  year = {2011},
  note = {\href{https://doi.org/10.4171/GGD/118}{doi:\nolinkurl{10.4171/GGD/118}}, numbering follows \href{https://arxiv.org/abs/0711.5018v1}{arXiv:0711.5018v1}}
}

@misc{MacManusVankov2026,
  author = {MacManus, Joseph P. and Vankov, Vladimir},
  title = {Undecidability in two-relator presentations and four-manifolds},
  howpublished = {Preprint, \href{https://arxiv.org/abs/2612.23192v1}{arXiv:2612.23192v1}},
  month = {14 December},
  year = {2026}
}

@article{MinasyanOsinWitzel2021,
  author = {Minasyan, Ashot and Osin, Denis and Witzel, Stefan},
  title = {Quasi-isometric diversity of marked groups},
  journal = {Journal of Topology},
  volume = {14},
  number = {2},
  pages = {488--503},
  year = {2021},
  note = {\href{https://doi.org/10.1112/topo.12187}{doi:\nolinkurl{10.1112/topo.12187}}; \href{https://arxiv.org/abs/1911.01137v3}{arXiv:1911.01137v3}}
}

@misc{OpenAIEG2026,
  author = {{OpenAI}},
  title = {A finitely generated counterexample to the {Eilenberg--Ganea} conjecture},
  howpublished = {Research manuscript, \href{https://github.com/openai/math/tree/main/preprints/A-finitely-generated-counterexample-to-the-Eilenberg-Ganea-conjecture-September-23-2026}{openai/math preprint archive}},
  month = {23 September},
  year = {2026}
}

@incollection{ScottWall1979,
  author = {Scott, Peter and Wall, Terry},
  title = {Topological methods in group theory},
  booktitle = {Homological group theory ({Proc. Sympos., Durham, 1977})},
  series = {London Mathematical Society Lecture Note Series},
  volume = {36},
  pages = {137--203},
  publisher = {Cambridge University Press},
  address = {Cambridge},
  year = {1979}
}

@book{Serre1980,
  author = {Serre, Jean-Pierre},
  title = {Trees},
  publisher = {Springer-Verlag},
  address = {Berlin-New York},
  year = {1980},
  note = {translated from the French by John Stillwell}
}

@article{Stallings1968,
  author = {Stallings, John R.},
  title = {On torsion-free groups with infinitely many ends},
  journal = {Annals of Mathematics. Second Series},
  volume = {88},
  number = {2},
  pages = {312--334},
  year = {1968},
  note = {\href{https://doi.org/10.2307/1970577}{doi:\nolinkurl{10.2307/1970577}}}
}

@article{Swan1969,
  author = {Swan, Richard G.},
  title = {Groups of cohomological dimension one},
  journal = {Journal of Algebra},
  volume = {12},
  pages = {585--610},
  year = {1969},
  note = {\href{https://doi.org/10.1016/0021-8693(69)90030-1}{doi:\nolinkurl{10.1016/0021-8693(69)90030-1}}}
}

@article{Whitehead1941,
  author = {Whitehead, J. H. C.},
  title = {On adding relations to homotopy groups},
  journal = {Annals of Mathematics. Second Series},
  volume = {42},
  number = {2},
  pages = {409--428},
  year = {1941},
  note = {\href{https://doi.org/10.2307/1968907}{doi:\nolinkurl{10.2307/1968907}}}
}

\end{document}